\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=24mm,bottom=26mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs,xurl}
\usepackage{xcolor}
\makeatletter
\newcommand{\inlinefigurecaption}[1]{\def\@captype{figure}\caption{#1}}
\makeatother
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Division by a Fixed Finite Dynamical System: Decision, Uniqueness and Exact Counting},pdfauthor={Nuutti Kuosa}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{explicitcorollary}{Corollary}

\title{\LARGE Division by a Fixed Finite Dynamical System:\\[3pt]
Decision, Uniqueness and Exact Counting}
\author{Nuutti Kuosa}
\date{16 December 2026}
\begin{document}
\maketitle

\begin{abstract}
Fix a nonempty finite dynamical system $A$. The input gives $H$ in
binary and a Boolean circuit for the successor map of $B$ on
$\{0,\ldots,H-1\}$. We count the isomorphism classes of finite maps
$X$ satisfying $A\times X\cong B$.

A fixed point of $A$ forces this count to be zero or one. Otherwise
we characterize exactly which functions of a binary string can be
realized as the count by constructing $B$ in polynomial time.
The count must have at most exponentially many bits, each bit must
be computable in polynomial space, and every prime factor of a
positive count must have polynomial bit length. These conditions
suffice even at the smallest period bound that allows two distinct
quotients. We determine the smallest target with two quotients
and prove its uniqueness up to isomorphism. For the union of a two-cycle and
a three-cycle, the critical period is six and the minimum size is
sixty states.

Existence, uniqueness and parity are PSPACE-complete whenever $A$
has at least two periodic states. With one periodic state the three
tests coincide and their complexity depends on the height of $A$.
The classifications persist when each successor bit reads only
constantly many state bits. For a target given by an explicit
successor table, every fixed $A$ admits polynomial-time exact counting.
\end{abstract}

\section{Introduction}

Two fixed points and a two-cycle both have two periodic states.
As divisors they behave quite differently. Write $C_i$ for a cycle of
length $i$ and use a coefficient for the number of disjoint copies.
For the same target $B=2sC_2$, with $s\ge1$, the complete lists of
quotients are
\[
\begin{array}{ccl}
 \text{divisor} & \text{number} & \text{quotients}\\[2pt]
 2C_1 & 1 & sC_2,\\
 C_2  & s+1 & (2s-2j)C_1+jC_2 \quad(0\le j\le s).
\end{array}
\]
Indeed, multiplication by $2C_1$ duplicates every component.
A quotient of a permutation must be a permutation, and a cycle
that gives period two after multiplication by $C_2$ has length one
or two. Each fixed point gives one two-cycle and each two-cycle
gives two. Yet for either divisor, deciding whether an arbitrary
circuit target has even one quotient is PSPACE-complete.

We fix a finite map $A$ and ask for the number
\[
  c_A(B)=\bigl|\{\, [X] : A\times X\cong B\,\}\bigr|.
\]
The two coordinates advance simultaneously. The brackets denote
isomorphism classes under arbitrary renaming of states. All maps
are nonempty. There is no size bound on a circuit for $X$ or for
a witnessing isomorphism. The input specifies $H=|B|$ in binary
and a Boolean circuit giving the successor of a state in $[0,H)$.
Complexity is measured in the total length of this description.
Even listing all target states may take exponential time.

Put $D=|A|$. We call the encoding on $[0,H)$ the interval model.
On a full bit cube the same complexity results hold if $D$ is a power
of two. Otherwise $D$ never divides the target size and the answer
on a full cube is always zero.

\subsection{Which tests are hard?}

Write $r$ for the number of periodic \emph{states} of $A$, $f$ for
its number of fixed points and $h$ for the largest distance to a
cycle. Thus a single two-cycle has $r=2$, $f=0$ and $h=0$.
We number bits starting at zero, so bit zero tests parity.

\begin{theorem}\label{main}
Fix any nonempty finite map $A$. The tests $c_A(B)>0$,
$c_A(B)=1$ and $c_A(B)$ odd each have the complexity in the table.
Completeness is under deterministic polynomial-time many-one
reductions. Here $E_d$ compares unordered rooted trees of height
at most $d$ given by circuits for valid paths.
\begin{center}
\begingroup\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}ll@{}}
\toprule
Structure of $A$ & Complexity of each test\\
\midrule
$r=1$, $h=0$ & Always yes\\
$r=1$, $h=1$ & $\mathsf{coNP}^{\mathsf{PP}^{\mathsf{NP}}}$-complete\\
$r=1$, $h=2$ & $\mathsf{coNP}^{\mathsf{PP}^{\mathsf{PP}}}$-complete\\
$r=1$, $h\ge3$ & $\mathsf{coNP}^{\mathsf{PP}^{E_{h-1}}}$-complete\\
$r\ge2$ & $\mathsf{PSPACE}$-complete\\
\bottomrule
\end{tabular}
\endgroup
\end{center}
The three lower bounds in each nontrivial row hold on targets
with at most one quotient class, even with a circuit for forward
iteration supplied. Each target produced for these bounds has
$D2^k$ states for some $k$. For $r\ge2$ its periodic part can be
prescribed to be that of $A$.

For every fixed $j>0$, bit $j$ of $c_A(B)$ is identically zero if
$f>0$ and PSPACE-complete to compute if $f=0$, also with forward
jumps. With $j\ge0$ given in binary the bit problem has the degree in
the table, except that the first row becomes the test $j=0$.
\end{theorem}

Whenever $f>0$, all three tests agree on every input. This includes
the first four rows and part of the last row. When $f=0$ the tests
can differ, but the reductions for these three tests use instances
on which they agree. Higher-bit hardness requires other instances.
Indeed, when $f=0$, even on
a supplied product $B=A\times X$ the questions of uniqueness, parity
and each fixed bit remain PSPACE-complete
(Theorem~\ref{bi:given}).

The first four rows lie in the counting hierarchy. We do not assume
that the displayed classes are distinct. At height three, $E_2$
compares multisets of degrees of stars. Deciding equality of a
single pair of degrees does not by itself settle this multiset
problem. Section~\ref{sec:conclusion} explains the connection to
the counting hierarchy.

\subsection{Which numbers can occur?}

A fixed point forces $c_A(B)\in\{0,1\}$ by the cancellation
criterion of Plo\v{s}\v{c}ica and Zelina \cite[Theorem~2]{PZ}
and Naquin and Gadouleau \cite[Theorem~34]{NG}.
For a divisor without a fixed point, we ask a uniform question.
Given a function $F$ of
a binary input $x$, can a polynomial-time algorithm construct a
target circuit $B_x$ with $c_A(B_x)=F(x)$ exactly? We call such
a function \emph{realizable}. The constructor must work for all $x$.
There is no scaling or decoding of the answer.

\begin{theorem}[Arithmetic characterization]\label{wh:prime}
Fix any $A$ without a fixed point. A function
$F:\{0,1\}^*\to\mathbb Z_{\ge0}$ is realizable if and only if
there is a polynomial $p$ such that, for $n=|x|$,
\begin{enumerate}
\item the binary length of $F(x)$ is at most $2^{p(n)}$,
\item given $x$ and a binary index $j$, bit $j$ of $F(x)$ can be
decided in deterministic polynomial space, with zeros beyond the
last bit, and
\item if $F(x)>0$, each of its prime factors has at most $p(n)$ bits.
\end{enumerate}
\end{theorem}

In particular every nonnegative polynomial-space function with
polynomially many output bits occurs. The restriction on prime factors
matters for longer outputs. The proof first obtains an equivalent
description by products of short integers (Theorem~\ref{whole}).
The upper bound factors the count into independent choices. The
converse constructs one group of components per factor.

\subsection{When can a second quotient first appear?}

Let $I$ be the set of periods of $A$. For a squarefree positive
integer $R$, write $\omega(R)$ for its number of prime factors.
Say $R$ \emph{meets} $I$ if $\gcd(a,R)>1$ for every $a\in I$.
For a period bound $M\ge\max I$ define
\[
 \mathcal R_M=\{R\text{ squarefree}: R\text{ meets }I,\
         \operatorname{lcm}(a,R)\le M\text{ for every }a\in I\}.
\]
It suffices to consider $R$ dividing $\operatorname{lcm}I$, since
deleting an unused prime preserves the conditions.

\begin{theorem}[Period and state thresholds]\label{main:threshold}
Fix $A$ and $M\ge\max I$. Restrict the periods of $B$ to be at most
$M$.
\begin{enumerate}
\item If $\mathcal R_M$ is empty then $c_A(B)\le1$ for every such $B$.
Otherwise every function of Theorem~\ref{wh:prime} is realizable
under this restriction.
\item In the latter case set
\[
   m_M=\min_{R\in\mathcal R_M}2^{\omega(R)-1}R.
\]
The least number of states of a target with more than one quotient
is $D m_M$. Exactly one target up to isomorphism attains this minimum,
and it has exactly two quotient classes. The least number of
\emph{periodic} target states is $r m_M$.
\end{enumerate}
\end{theorem}

The state minima here range over finite maps of arbitrary positive
size. We treat rounding to a power of two separately. The proof
in Section~\ref{sec:cap} also works for any fixed divisor-closed set
of permitted periods. If $M<\max I$ no quotient exists.

For $A=C_2+C_3$ a number meeting $I$ must be divisible by six.
At $M=3$ existence is already PSPACE-complete. At $M=5$ every
positive answer still has a unique quotient. At $M=6$ the full
arithmetic characterization applies. The least ambiguous target is
\[
        6C_2+6C_3+5C_6
        \ \cong\ (C_2+C_3)\times(C_6+6C_1)
        \ \cong\ (C_2+C_3)\times(3C_2+2C_3).
\]
The two quotients of this particular target were computed
in \cite[pp.~6--7]{two}. The theorem shows why sixty states are
necessary and why there is only one minimizing target. The factor
five in $5\cdot12$ makes the interval model essential here.

\subsection{Local successors and varying divisors}

A successor is \emph{local} with bound $d$ if, on valid states, each
output bit is a function of at most $d$ state bits. A bit can feed
many outputs. Locality applies to one step. A separate jump circuit
need not be local.

\begin{theorem}\label{main:local}
For every fixed $A$, the hardness statements of Theorem~\ref{main}
hold for local successors with a bound depending only on $A$, even
when every target period divides $\operatorname{lcm}I$.
For $f=0$, every function of Theorem~\ref{wh:prime} is realizable
with the same restrictions. For an everywhere positive function
one can also supply a local quotient and give the target as the
literal product with $A$.
\end{theorem}

With a cap $M\ge\max I$, the three tests in the table retain their
complexity. The local realization of the entire numerical class
holds precisely when $\mathcal R_M$ is nonempty
(Section~\ref{sec:cap}).
In the numerical construction the set of allowed lengths is bounded,
but cycle multiplicities may grow. Prescribing the entire periodic
part to agree with that of $A$ would force at most one quotient.

Our last extension allows both maps to vary. Keeping only the
periodic part of the divisor fixed suffices, provided that in the
one-state case the height is controlled.

\begin{theorem}\label{uniform}
Fix any nonempty permutation $P$ and give both $A$ and $B$ by
successor circuits, promising that the periodic part of $A$ is $P$.
\begin{enumerate}
\item For every fixed height $h$ of $A$, Theorem~\ref{main} holds
unchanged. The result also holds for a fixed upper bound on the height,
using the row for that bound.
\item With no height bound, existence, uniqueness, parity and the
binary-index bit problem are PSPACE-complete for \emph{every} $P$.
If $|P|=1$, hardness holds even for an explicitly given path ending
in a loop. The fixed positive bits vanish if $P$ has a fixed point,
and are otherwise PSPACE-complete.
\end{enumerate}
These statements apply in the interval model and on full cubes
whenever the family of divisors is nonempty. Hardness holds with
jump circuits for both maps. The hard instances for existence,
uniqueness and parity can have at most one quotient.
\end{theorem}

For a single periodic state the challenge in part 1 is to divide
by a multiset of exponentially many trees, presented implicitly.
A short algebraic inverse will suffice. We prove that it exists
by separating tree types with positive integers, but verify the
inverse using only comparisons of trees (Section~\ref{lo:short}).
With no height bound we instead use a polynomial-space algorithm
that allows even the periodic part to vary when its period lcm has
polynomially many divisors (Theorem~\ref{sp:upper}).

\subsection{Earlier work and proof strategy}\label{sec:earlier}

Porreca and Rolland \cite[Sec.~7]{pr} ask about solving polynomial
equations over dynamical systems represented by Boolean circuits.
Rolland \cite[pp.~134 and 231]{rolland} proposes a PSPACE-hardness
argument for succinct polynomial equations via functional graph
isomorphism and asks about PSPACE membership. For division by a
fixed factor, Theorem~\ref{main} gives membership and proves
PSPACE-completeness in the interval model whenever the divisor
has at least two periodic states. Corollary~\ref{cor:circuit-iso}
records the PSPACE-completeness of isomorphism for circuit-specified
finite maps. This follows from the prefix-tree hardness result of
Lohrey and Mathissen \cite[Theorem~3.12]{LM} and the polynomial-space
isomorphism test used by Aracena et al.\ \cite[proof of Theorem~7]{ABG}.
For explicit inputs the NP-completeness question raised in
\cite[Sec.~7]{NG} was answered in \cite{explicit}, where the
divisor varies with the input.

\paragraph{What changes with an explicit target?}
Bridoux et al.\ \cite[Theorem~1 and Lemma~2]{BCPR} count quotients
of explicit sums of cycles in polynomial time for each fixed divisor.
They ask whether division by every fixed functional digraph can be
decided in polynomial time on arbitrary explicit targets
\cite[Sec.~6, p.~18]{BCPR}. In the same paragraph they suggest
adapting their method to arbitrary explicit targets when the
divisor is a sum of cycles. Corollary~\ref{cor:explicit} answers
the general question and gives exact counts by applying our
reconstruction for circuit inputs to successor tables. The explicit result also
follows by combining earlier results on supports, cancellation and
cycle counting, as explained in that section. The PSPACE-hardness
results here concern targets presented by circuits.

For related explicit algorithms, Porreca and Rolland
\cite[Theorem~61]{pr} solve pseudo-injective equations.
Rolland \cite[Theorems~4.42--4.43]{rolland} gives integer equations
for component multiplicities and a polynomial-time algorithm when
both the number of distinct target component types and the shortest
divisor period are bounded. For a divisor consisting of two cycles,
\cite[Corollary~8.2]{two} also handles targets with transient states
by grouping components according to their repeating tree patterns.

\paragraph{Cancellation and recovery.}
For cancellation of rooted trees and their infinite unrolls see
\cite[Theorems~3.8--3.9]{DFPR} and \cite[Lemmas~21--22]{NG}.
Naquin and Gadouleau \cite[Theorem~31]{NG} prove uniqueness among
connected quotients. For algorithms see
\cite[Theorem~3.10 and Algorithm~3.12]{DPPRR} and the dendron
division algorithm \cite[Theorem~39]{NG}.
Here the algorithm must recover the relevant trees in polynomial
space even when a branch has exponential length.
For divisors without a fixed point, the collision in
\cite[Lemma~33]{NG} supplies the construction behind our upper
bound on the cost of ambiguity. Section~\ref{sec:mass} proves a
matching lower bound and describes every equality case.

\paragraph{Why arbitrary fixed divisors require care.}
Lohrey and Mathissen \cite[Theorem~3.12]{LM} prove PSPACE-hardness
of isomorphism for prefix trees specified by acyclic nondeterministic
finite automata accepting prefix-closed languages. After handling
empty languages by testing reachability in the automata, use a
common Boolean cube with enough addresses for all words up to the
path-length bound and two extra vertices. A circuit can test whether
a word is accepted in polynomial time. Map each nonempty accepted
word to its immediate prefix. Map the empty word to an extra vertex
pointing to the fixed root, and send unused addresses to the root.
The extra vertex is the unique nonleaf child of the root off the
loop. Its subtree recovers the prefix tree, and an isomorphism of
the prefix trees extends over the unused addresses because the cubes
have the same size. This gives the lower bound on full cubes in
Corollary~\ref{cor:circuit-iso}.

The disjoint union of the two maps is divisible by two fixed points
precisely when the trees are isomorphic. The same source problem
gives hardness for every fixed permutation on at least two states. Use its cycles as the periodic part of the
target, attaching the first tree at all but one phase and the second
tree at the remaining phase. The roots are the phases themselves.
A quotient must have just one periodic state. Multiplication by
a permutation repeats the tree at that state at every phase, since
each step in the permutation has a unique predecessor. Conversely,
if the trees agree, either tree with a loop at its root is a quotient.
This argument leaves open how to force hardness when the periodic
states of the divisor have different incoming trees.

\paragraph{Guide to the proofs.}
Three features of the divisor play different roles. First, keeping the image of
$B^h$ intact allows us to recover the effect of multiplication by
the periodic part of $A$ in polynomial space, even with arbitrarily
long transient paths (Section~\ref{sec:space}). Second, two periodic
states suffice to detect a change that no alternative quotient can
repair (Section~\ref{sec:hard}). With just one periodic state the
problem becomes local. We divide bounded-depth trees by signed
inversion and realize matching constraints by a single connected
target (Sections~\ref{sec:local} and~\ref{sec:dom}). Third, a fixed
point is necessary and sufficient for cancellation
\cite[Theorem~2]{PZ}, \cite[Theorem~34]{NG}. Section~\ref{sec:bits} uses the
failure of cancellation to transfer hardness to higher bits.
Even when a quotient is given, testing uniqueness and reading
individual bits remain hard in the noncancellative case
(Theorem~\ref{bi:given}).

For the count itself, Section~\ref{sec:whole} first keeps independent
choices apart by coprime lengths. Sections~\ref{sec:locality}
and~\ref{sec:tables} replace these lengths by rooted trees.
Section~\ref{sec:cap} then determines the exact period and state
costs of ambiguity. Readers interested mainly in the minimum
size can go directly from the word decomposition in
Section~\ref{sp:words} and the projection rule in
Lemma~\ref{bi:project} to Theorem~\ref{cap:mass}.

\section{Models and elementary tools}\label{sec:pre}

A finite map is a function from a nonempty finite set to itself.
Isomorphisms are bijections commuting with the maps. A component means a
weakly connected component of the successor graph. It has a directed
cycle, possibly a loop, and rooted predecessor trees attached to the cycle.
Its period is the cycle length. The height of the map is the largest
distance to the periodic states. Products advance both coordinates
by one step, and sums are disjoint unions. Write $C_i$ for the
directed cycle of length $i$ and use a nonnegative integer coefficient
for a number of copies. In particular
\[
           C_i\times C_j\cong\gcd(i,j)\,C_{\operatorname{lcm}(i,j)}
\]
by following each pair until its first return.

In the interval model the input gives $H\ge 1$ in binary and a circuit
on $b=\lceil\log_2 H\rceil$ input and output bits. Use states
$0,\ldots,H-1$, ignoring larger inputs and interpreting out-of-range
outputs as zero. For local maps the locality bound applies to the
resulting successor on valid states. In our constructions the raw
output is already in range on these states. For $H=1$ the map is
trivial. On the full cube $H=2^b$ all bit strings are states.
We discuss well-formed descriptions, or
equivalently use any polynomial-time default decoding to a valid
instance on malformed strings. The circuit has an explicit interface,
so $b$ is at most the description length. A supplied forward jump
circuit on an additional $b$ bits is promised to give $B^t$ for
every $b$-bit integer $t\ge0$. Algorithms for upper bounds can ignore
it. No algorithm is being asked to verify this promise. For a varying
divisor the same encoding applies to $A$ with $D$ in place of $H$.
Structural restrictions on the divisor are promises, and complexity
bounds refer to the total input length.

\paragraph{Notation.}
The table collects the main symbols used in more than one argument.
\begin{center}
\small
\begin{tabular}{@{}p{0.25\linewidth}p{0.65\linewidth}@{}}
\toprule
Symbol & Meaning\\
\midrule
$D,H$ & Numbers of states of the divisor $A$ and the target $B$.\\
$r,f,h$ & Number of periodic states, number of fixed points and height of $A$.\\
$P$ & Restriction of $A$ to its periodic states.\\
$c_A(B)$ & Number of quotient isomorphism classes.\\
$I,L,\tau(L)$ & Divisor periods, their least common multiple, and the number of positive divisors of $L$.\\
$I_R,J$ & State sets in the reconstruction arguments. They are $R\cap\operatorname{im}B^h$ and $\operatorname{im}B^h$, respectively.\\
$U_F^k(v)$ & Rooted tree of backward walks from $v$ through depth $k$.\\
$\times,\odot$ & Synchronous product of maps and equal-depth product of rooted trees.\\
$\tau_t,\mathcal C(T)$ & Truncation at depth $t$ and the multiset of child trees at the root of $T$.\\
$E_d$ & Isomorphism of circuit-specified rooted trees of depth at most $d$.\\
$\mathcal J$ & Divisor-closed set of permitted target periods.\\
$Z_+,Z_-,w(R)$ & The two parts of the signed cycle construction and the number of states per part for an admissible $R$.\\
\bottomrule
\end{tabular}
\end{center}
In the local proofs in Sections~\ref{lo:reconstruction}
and~\ref{lo:constant}, $I$ denotes the image of an iterate.
Throughout the period arguments, $I$ denotes a set of lengths.

\subsection{Separation and cancellation}

For a map $F$, a vertex $v$ and $k\ge0$, let $U_F^k(v)$ consist of
the backward walks from $v$ of length at most $k$, ordered by extension.
Repetitions are permitted. An ordinary rooted tree is unordered,
and its height counts edges. Its product $S\odot T$ with another
rooted tree pairs nodes at equal depths and uses the paired parents.
This equal-depth product pairs the backward walks in a product of maps.
\[
   U_{F\times G}^k(v,w)\cong U_F^k(v)\odot U_G^k(w).
\]
We also use formal rational sums of tree types or of connected
map types. Extend products bilinearly, expanding any disconnected
result as the sum of its components.

\begin{lemma}\label{pre:cancel}
Homomorphism counts from connected maps distinguish rational sums
of connected map types. Counts from rooted tests of height at most $k$
distinguish rational sums of rooted tree types of height at most $k$.
On the latter space multiplication by a nonnegative forest containing
a tree of height $k$ is injective.
\end{lemma}

\begin{proof}
A homomorphism commutes with successors for maps, and preserves
the root and parents for rooted trees. It respects depths in the
tree case. Each count is additive in the target and multiplicative
under the relevant product, hence extends to formal sums.

For either kind of test $S$, first group its homomorphisms by their
kernel equivalence relations. For each kernel the induced map from
the quotient of $S$ is injective. For maps, only successor-compatible
relations occur. For trees, classes lie within levels and equivalent
nonroots have equivalent parents. Conversely any such relation
followed by an injection gives exactly that kernel. Each quotient
is again a test of the allowed kind. The equality relation contributes
the injection count from $S$ itself. Every other relation gives a
smaller test. By induction the homomorphism counts determine all
injection counts, also on signed sums.

If a nonzero difference had all counts zero, take a largest type
in its support as source. Injection is impossible into smaller types,
and between equal sizes it implies isomorphism. The injection count
is therefore the nonzero coefficient times the automorphism number,
a contradiction. Finally, any rooted test of height at most $k$ maps
to a single path of length $k$, by depth. Its count on the stated
forest is positive. Multiplicativity and separation give cancellation.
\end{proof}

\subsection{Succinct trees and counting oracles}

For constant $d$, a tree in $E_d$ has an empty root address and up to
$d$ child indices on a path, each of a fixed polynomial bit length
given by the circuit interface. A circuit tests a prefix, given its
length and indices with canonical zero padding. An address is valid
when every nonempty prefix passes. Each valid sequence names one
vertex and the edge goes to its preceding prefix. The test $E_d$
asks for unordered rooted isomorphism of two such trees. Malformed
encodings have answer no. The oracle $E_0$ is trivial on valid trees.
Numerical bounds on the address length may always be increased
by requiring unused bits to be zero. For $s\le d$ we can use
an $E_d$ query for $E_s$ by rejecting addresses longer than $s$.
In particular, $E_1$ queries below use no additional oracle.

We use $\mathsf{PP}^O$ for strict majority with oracle $O$, and
$\mathsf{GapP}^O$ for differences of two accepting-path counts.
A positive gap is equivalent to strict majority. Indeed pad the
two witness domains to a common size with rejecting strings, then
take the accepting strings on the first side and the rejecting
strings on the second. Thresholds of polynomial bit length can be
subtracted in the gap. Sums over polynomial-bit indices and products
of polynomially many uniform signed counts remain signed counts,
by choosing the index or guessing the paths independently and
multiplying their signs. These conventions also permit zero contributions.

\begin{lemma}\label{pre:oracle}
For $d\ge1$ we have $E_d\in\mathsf{PP}^{E_{d-1}}$, and
$\mathsf{PP}^{E_1}=\mathsf{PP}^{\mathsf{PP}}$.
\end{lemma}
\begin{proof}
Pool the children of two roots, assigning signs $+1,-1$ by side.
Sum the products of signs over ordered pairs with isomorphic child
trees, including self-pairs. The result is a sum of squares of
frequency differences, hence zero exactly on equality. This gap
uses only $E_{d-1}$. Subtract twice its value from one and test
positivity.

Conversely, an $E_1$ query compares degrees of stars. The accepting
count of a polynomial-time witness predicate is the degree of the
star with exactly the accepting addresses as children. A guessed
integer can be represented by allowing precisely the addresses
smaller than it. On each signed outer path of a
$\mathsf{PP}^{\mathsf{PP}}$ computation, guess the exact accepting
counts of its successive oracle queries, simulating answers by
thresholding them. Use fixed-width fields and canonical padding.
Check each count by the star comparison. Exactly one transcript is
correct, and all others receive weight zero. This preserves the
outer gap using $E_1$ alone.
\end{proof}

\section{A polynomial-space algorithm with no height bound}
\label{sec:space}

\begin{theorem}\label{sp:upper}
For every fixed nonempty finite map $A$, deterministic polynomial space
suffices to decide whether $c_A(B)>0$, whether $c_A(B)=1$, and whether
bit $j$ of $c_A(B)$ is one. Here $j\ge0$ is given in binary and
bit zero is the least significant bit. The result holds for both
interval and full-cube inputs. More generally, both maps may be
specified by circuits, provided the number of positive divisors of
the least common multiple of the periods of $A$ is polynomially
bounded in the input length, with a fixed polynomial.
\end{theorem}

Let $P$ be the permutation induced by $A$ on its $r$ periodic states.
We recover a single map $T$ that must be isomorphic to $P\times X$
for every quotient $X$. To do so we keep the image of $B^h$ intact
and divide trees through depth $h+1$. The main challenge is to avoid
an exponential stack when $h$ itself is large. We then count
solutions of $P\times X\cong T$ in independent groups of polynomial
dimension.

If $D$ does not divide $H$, the count is zero. Otherwise put $n=H/D$.
Both cardinalities have polynomial bit length. By scanning states
and iterating successors with binary counters we can compute $h$,
periods and distances to cycles in polynomial space. No jump circuit
is needed.

\paragraph{Why introduce an intermediate map?}
Cancelling a fixed point would settle uniqueness, but it does not
construct the quotient. Instead we will solve a linear system for
$T$ using $A\times T\cong P\times B$. Its columns come from the
trees recovered at the image of $B^h$. Once $T$ is known we can
forget the transient part of $A$ entirely. The equivalence
\eqref{sp:reduction} will justify this also on no instances.

\subsection{Access to large trees and linear systems}

We use implicit objects whose elements have distinct names of polynomial
bit length. We can scan the names, test membership and query a parent or
successor in polynomial space. This convention permits repeated scans in
place of stored lists. All space bounds are in the input length.

\begin{lemma}\label{sp:iso}
Isomorphism of two such rooted trees, or of two such connected maps, can
be tested in polynomial space.
\end{lemma}

\begin{proof}
In a rooted tree we can recognize the descendants of a vertex by following
parents. A scan gives the size of its subtree, including the vertex itself.
Compare two subtrees by first requiring a common size \(s\). In each,
at most one child subtree can have size greater than \(s/2\). For each
child subtree of size at most \(s/2\) on either side, use it as a probe
and recursively count its isomorphic copies among the small child
subtrees on each side. Require equal counts. This checks equality of the
two multisets of small subtrees. Require that a larger child exists on
both sides or on neither. In the first case continue at the two larger
children, reusing the current frame. In the second case accept.
Every new frame thus at least halves the size, so the stack has polynomial
depth.

In a finite map, successor iteration with a binary counter detects periodic
states and their periods. Enumerate components by their least periodic
states in the order of the names. After deleting the cycle edges, the tree
at a cycle vertex consists of the states whose first periodic iterate
is that vertex, allowing zero steps. Compare cycle lengths and try each
rotation, testing the attached rooted trees one pair at a time. This
exhausts the possible isomorphisms on the directed cycles.
\end{proof}

In particular, we can enumerate distinct types in an implicit list by
comparing each item with all earlier items. The same access convention
applies to a fixed number of products, using tuples as names.

\begin{lemma}\label{sp:linear}
Let \(Mz=v\) be an integer system with at most \(N\) rows and at most
\(N\) columns, where \(N\geq 2\) has polynomial bit length. Suppose that
the dimensions and entries are available in polynomial space, all entries
of \(M,v\) have absolute value at most \(N\), and \(M\) has full column
rank over the rationals. In polynomial space one can decide whether there
is an integral solution in \([0,N]\) in every coordinate and, if so,
compute any specified coordinate.
\end{lemma}

\begin{proof}
With no columns it suffices to check \(v=0\). For \(q>0\) columns let
\(G=M^{\mathsf T}M\). Then
\[
  0<\det G\leq q!\,N^{3q}\leq N^{4N}.
\]
We can find a prime \(p>N\) with \(\det G\not\equiv 0\pmod p\) by trial division
and modular determinant tests, stopping by \(2N^{10}\). Indeed, for
\(m=N^{10}\), the binomial coefficient \(\binom{2m}{m}\) is at least
\(2^m\). The contribution of each prime to this coefficient is at most
\(2m\), since for each power \(p^a\) the difference
\(\lfloor 2m/p^a\rfloor-2\lfloor m/p^a\rfloor\) is zero or one.
Thus there are at least \(m/\log_2(2m)>N+4N\log_2 N\) primes up to
\(2m\), more than enough to avoid the small primes and the prime
divisors of \(\det G\).

For the determinant tests and subsequent linear solve, write
\(\det(I-tU)=\sum_{j=0}^q c_jt^j\) for any required \(q\)-by-\(q\)
matrix \(U\) over the field of \(p\) elements. Differentiating the
determinant and expanding \((I-tU)^{-1}\) as a formal power series gives
\[
 c_0=1,\qquad
 c_j=-j^{-1}\sum_{i=1}^{j}\operatorname{tr}(U^i)c_{j-i}
 \quad(1\leq j\leq q).
\]
All these inverses exist since \(p>q\). Let \(L\) be the strictly lower
triangular matrix indexed from \(0\) to \(q\) with
\(L_{jk}=-j^{-1}\operatorname{tr}(U^{j-k})\) for \(k<j\).
The coefficient vector is \((I+L+\cdots+L^q)e_0\), where \(e_0\)
is the first unit vector, and \(\det U=(-1)^q c_q\).
To compute one entry of a matrix power with exponent at least two,
split the exponent into two nearly equal parts and sum over the
intermediate index, recomputing entries as needed.
Powers of \(L\) and, inside their entry queries,
powers of \(U\) each require \(O(\log N)\) frames of polynomial size.

Use Cramer's rule modulo the chosen \(p\) on
\(Gz=M^{\mathsf T}v\). Take the least nonnegative residues, reject
coordinates above \(N\), and check \(Mz=v\) over the integers by
recomputing coordinates. Any bounded integral solution would have been
recovered exactly since \(p>N\). The final check also handles inconsistent
systems whose normal equations have a bounded integral solution.
\end{proof}

\subsection{Rooted division without a stack of transient height}

\begin{lemma}\label{sp:root}
Given implicit rooted trees $S,Y$ with $S$ of height $k$ and $Y$
of height at most $k$, one can decide in polynomial space whether
$S\odot Q\cong Y$ for a rooted tree $Q$ of height at most $k$.
If it exists, $Q$ is unique and admits polynomial-space access.
This holds even if $k$ is exponential.
\end{lemma}

\begin{proof}
Uniqueness follows from Lemma~\ref{pre:cancel}. Choose a path
$s_0,\ldots,s_k$ from the root of $S$ to a deepest vertex. We store
only the endpoint and obtain $s_i$ by parent iteration. Our candidate
will be a subtree of $Y$. To decide which children to keep at a node,
we use its \emph{original} child subtrees. In particular we never
have to finish a recursive division before processing a parent.

For a node $y$ at depth $i<k$, let $S_1,\ldots,S_b$ be the child
subtrees at $s_i$, and let $U$ be the one rooted at $s_{i+1}$.
Put $j=k-i-1$, so $U$ has height $j$. Make one row for each distinct
type $R$ among the children of $y$, with right side its frequency.
For each such type $W$, try to construct a column. For every $S_\ell$
look for a row satisfying
\begin{equation}\label{sp:cross}
                  R\odot U\cong W\odot S_\ell .
\end{equation}
There is at most one by cancellation. Discard the column if some
required row is absent. Otherwise count how often each row is found.
In particular the entry at $W$ is positive, from $S_\ell=U$.

Some surviving $W$ may not be divisible by $U$. Even with these extra
columns the matrix has full column rank. Indeed, given a dependence
with coefficients $\lambda_W$, view it as a zero formal sum of row
types. Multiplying by $U$ and using \eqref{sp:cross} gives
\[
           \Bigl(\sum_\ell S_\ell\Bigr)\odot
                      \Bigl(\sum_W\lambda_W W\Bigr)=0 .
\]
The forest contains $U$ and all $W$ have height at most $j$.
Lemma~\ref{pre:cancel} gives $\lambda_W=0$ for every $W$.

Solve for nonnegative integer multiplicities by Lemma~\ref{sp:linear}
with $N=2+|S|+|Y|$. Every coordinate is bounded by the frequency of
its own row, by the positive entry there. Keep the indicated number
of children of each type in order of their names. Discarded columns
receive zero. On failure take the empty selection at this node.
Retain the root of $Y$ and exactly the vertices reached along retained
edges. Call this tree $\widehat Q$.

Suppose that the original subtree at $y$ is the product of the
subtree at $s_i$ and a tree $Q_y$ of height at most $k-i$. For each
child type $V$ of $Q_y$, the type $W=U\odot V$ occurs below $y$.
Its column survives, with rows given by $S_\ell\odot V$. Distinct
$V$ give distinct $W$. Their genuine multiplicities, assigning zeros
to the other columns, solve the system and hence are precisely the
numbers retained. Any retained occurrence of type $W$ is a product
of $U$ and $V$ up to isomorphism. The same argument applies there.
Induction on remaining depth, with the singleton as base case,
proves that on a true product $\widehat Q\cong Q$.

To test membership of a vertex in $\widehat Q$, scan its ancestor
path and apply the local selection rule at each edge in turn.
Each entry query uses only products of two original subtrees and
Lemma~\ref{sp:iso}. In particular it never queries a selection at
a descendant. This provides polynomial-space access. Finish by
testing $S\odot\widehat Q\cong Y$ explicitly by the isomorphism
algorithm. This test rejects any false positive left by the local
rules and succeeds whenever a quotient exists.
\end{proof}

The final product test in Lemma~\ref{sp:root} uses the implicit
isomorphism test of Lemma~\ref{sp:iso}.

\subsection{Recovering the periodic first coordinate}

Call a length \emph{visible} if it is divisible by some cycle length of
\(A\). All cycle lengths of a product with \(A\) or \(P\) are visible,
as they are least common multiples of lengths in the factors. If \(B\)
has an invisible cycle length, return count zero.

We construct a list of connected types containing every component type of
\(P\times X\) whenever \(A\times X\cong B\). For each component \(R\)
of \(B\) keep the successor-closed set
\[
 I_R=R\cap\operatorname{im}(B^h)
\]
with its original edges. It contains the entire cycle. Take \(b_0\)
to be the least state on this cycle and let \(\ell\) be its length.
Try each periodic state \(a_0\) of \(A\) whose period divides \(\ell\).
For \(y\in I_R\) define
\[
 d(y)=\min\{d\geq 0:B^d(y)=b_0\},\qquad
 a(y)=P^{-d(y)}(a_0).
\]
The inverse is taken within the permutation \(P\).

For this choice of \(a_0\), use Lemma~\ref{sp:root} at each \(y\in I_R\)
to solve
\begin{equation}\label{sp:walk}
 U_A^{h+1}(a(y))\odot Q_y\cong U_B^{h+1}(y),
 \qquad \operatorname{height}(Q_y)\leq h+1 .
\end{equation}
The first tree has height \(h+1\) since \(a(y)\) is periodic.
Discard the choice if any division fails. At each \(y\), attach fresh
copies of exactly those child subtrees of \(Q_y\) whose height is
strictly less than \(h\), with their roots pointing to \(y\). This
produces a connected candidate with the original cycle of \(R\).
Discard it if its size exceeds $H$. A genuine candidate belongs
to $P\times X$, which has $rH/D\le H$ states. For $h=0$ we may
simply take $R$ as the candidate.

\medskip
\noindent\begin{minipage}{\linewidth}
\textbf{Example.}\enspace
Let $A$ have a two-cycle $a_0\leftrightarrows a_1$ and one extra
state $\alpha\to a_0$. Let $X$ be the path $x_2\to x_1\to x_0$
with a loop at $x_0$. For $B=A\times X$, the height of $A$ is
$h=1$ and $I_R=\operatorname{im}B=\{a_0,a_1\}\times\{x_0,x_1\}$.
Choose $b_0=(a_0,x_0)$ and first coordinate $a_0$ at $b_0$.
From $(a_1,x_1)$ the target reaches $b_0$ in one step, so its
first coordinate is $P^{-1}(a_0)=a_1$. From $(a_0,x_1)$ it
takes two steps, giving $P^{-2}(a_0)=a_0$.
The two $x_2$-states of $P\times X$ are then recovered as leaves.

\smallskip
\begingroup
\centering
\setlength{\fboxsep}{4pt}
\newcommand{\retainedstate}[1]{\colorbox{blue!10}{\strut$#1$}}
\newcommand{\restoredstate}[1]{\colorbox{green!16}{\strut$#1$}}
\begin{tabular}{@{}c@{\qquad}c@{\qquad}c@{\qquad}c@{\qquad}c@{}}
\small Restored & & \multicolumn{3}{c}{\small Retained from $\operatorname{im}B$}\\[4pt]
\restoredstate{(a_0,x_2)} & $\longrightarrow$ &
\retainedstate{(a_1,x_1)} & $\longrightarrow$ &
\retainedstate{(a_0,x_0)}\\[1pt]
& & & & $\downarrow\ \uparrow$\\[1pt]
\restoredstate{(a_1,x_2)} & $\longrightarrow$ &
\retainedstate{(a_0,x_1)} & $\longrightarrow$ &
\retainedstate{(a_1,x_0)}
\end{tabular}

\medskip
\colorbox{black!7}{\strut\small Outside $P\times X$\quad
   $(\alpha,x_0),\ (\alpha,x_1),\ (\alpha,x_2)$}
\par
\endgroup
\inlinefigurecaption{Recovery in the nine-state product of the
two-cycle with one extra predecessor and the three-state path
ending in a loop. The arrows show the reconstructed $P\times X$.}
\label{fig:recover-periodic-part}
\end{minipage}
\par\medskip

\begin{lemma}\label{sp:list}
If \(B\cong A\times X\), the list contains every component type of
\(P\times X\). The list can be scanned in polynomial space, with
polynomial-space access to its members.
\end{lemma}

\begin{proof}
Fix such an isomorphism and identify the states of \(B\) with pairs.
Every component \(R\) contains exactly one component of \(P\times X\),
since the restriction keeps every cycle and each retained state still
reaches its original cycle. Choose \(a_0\) to be the first coordinate of
\(b_0\). Taking the image of the \(h\)-th iterate coordinatewise gives
\[
 I_R=R\cap\bigl(\operatorname{im}(A^h)\times
                     \operatorname{im}(X^h)\bigr).
\]
Here \(\operatorname{im}(A^h)\) is precisely the state set of \(P\).
Thus for \(y\in I_R\) the first coordinate must be \(a(y)\).
Writing \(y=(a(y),x)\), the product identity for backward walks and
uniqueness in Lemma~\ref{sp:root} give \(Q_y\cong U_X^{h+1}(x)\).

Each predecessor \(x'\) of \(x\) lifts uniquely to a predecessor of
\(y\) in \(P\times X\). The lift lies in \(I_R\) exactly when \(x'\)
admits a backward walk of length \(h\), equivalently when its child
subtree in \(U_X^{h+1}(x)\) has height \(h\). Its edge is then already
present. Every other predecessor is transient and its entire backward
tree occurs in the truncation. All its backward steps lift uniquely
through \(P\). No vertex of this lifted tree lies in \(I_R\), by
successor closure. These trees are disjoint and exhaust the missing
states of the component of \(P\times X\), since each such state has a
unique first entry into \(I_R\). The construction therefore gives that
component, whose size is at most \(rn\leq H\).

For access, test membership in \(\operatorname{im}(B^h)\) by a scan and
compute \(d(y)\) by iteration. A vertex of \(U_F^k(v)\) is named by
\((d,z)\) with \(0\leq d\leq k\) and \(F^d(z)=v\), since the starting
state and length determine the walk. Thus each target walk tree has
at most \((h+2)H\) vertices. Keep the original names on \(I_R\) and
name each attached vertex by \(y\) and its name in \(Q_y\), using
distinct tags for the two kinds of names. The height test on the child
branch uses a descendant scan. Before the size check there are at most
\(H+(h+2)H^2\) vertices per candidate and at most \(rH\) candidates,
indexed by \((b_0,a_0)\). These bounds and Lemma~\ref{sp:root} give
the asserted access.
\end{proof}

\subsection{Determining multiplicities}

On rational linear combinations of connected types of visible length,
multiplication by \(A\) is injective, as is multiplication by \(P\).
Indeed, for a connected test map \(F\), the number of homomorphisms
from \(F\) to \(A\) is positive exactly when the cycle length of \(F\)
is visible. Its cycle must map to a cycle whose length divides its own,
and one can then map all transient vertices along that same cycle. The criterion
for \(P\) is identical. If \(A\times Z=0\) for a signed sum \(Z\)
supported on visible lengths, multiplicativity forces all tests of
visible length to vanish on \(Z\). Tests of invisible length also vanish
because they cannot map into a component of visible length. Separation
by connected homomorphism counts gives \(Z=0\), and the same argument
works for \(P\).

Retain one copy of each distinct candidate type \(V\) in
Lemma~\ref{sp:list}. Solve for their multiplicities in a map \(T\)
satisfying
\begin{equation}\label{sp:equation}
                  A\times T\cong P\times B .
\end{equation}
The column of \(V\) counts components of \(A\times V\) by type. Include
as rows every type seen in any column or in \(P\times B\), giving
right hand side zero to types absent from \(P\times B\). The columns
are independent by injectivity, since all candidates have visible
length. The products have at most \(DH\) states each and the rows
before removal of duplicates number at most \((rH+1)DH\).
Lemma~\ref{sp:iso} supplies the comparisons for these scans.
Any solution has \(|T|=rn\leq H\) by taking sizes, so
Lemma~\ref{sp:linear} with \(N=2+(rH+1)DH\) suffices. If there is no
nonnegative integral solution, the count is zero by
Lemma~\ref{sp:list} and associativity and commutativity of products.
Otherwise a vertex of \(T\) is named by its candidate, copy index and
local vertex.

For this \(T\) we have, for every \(X\),
\begin{equation}\label{sp:reduction}
 A\times X\cong B \quad\Longleftrightarrow\quad P\times X\cong T .
\end{equation}
In the forward direction \(P\times X\) is a solution of
\eqref{sp:equation} supported on the list, hence is the unique such
solution. Conversely, substituting \(P\times X\) in \eqref{sp:equation}
gives \(P\times(A\times X)\cong P\times B\). Both \(A\times X\) and
\(B\) have only visible lengths, so we can cancel \(P\).
In particular different choices of \(a_0\) contribute no extra factor
to the count.

\subsection{Counting the quotients by a permutation}\label{sp:words}

Read the rooted trees attached to the cycle of a connected map in
successor order, recording their isomorphism types. Write this cyclic
sequence as repetitions of its shortest word \(w\), considered up to
rotation. The word and the actual cycle length \(t\), a multiple of
\(e=|w|\), determine the connected type. Test divisors of the cycle
length to find \(e\), and compare words by trying rotations and applying
Lemma~\ref{sp:iso} at corresponding positions. These scans let us
enumerate each distinct word of \(T\) once.

The product of a cycle of length \(i\) with a component of word \(w\)
and length \(t\) has \(\gcd(i,t)\) components of length
\(\operatorname{lcm}(i,t)\), all with word \(w\). Indeed, the pairs
on the two cycles split into orbits of that length, and each backward
step lifts uniquely in the first coordinate. As \(P\) is nonempty,
every word in a quotient must therefore occur in \(T\).

Let \(p_i\) count the cycles of length \(i\) in \(P\). For a fixed word
\(w\) of \(T\), let \(y_s\) count its components of cycle length \(s\)
in \(T\), and let \(x_t\) count those of length \(t\) in the proposed
quotient. The conditions for this word on the integer variables \(x_t\) are
\begin{align}
 y_s&=\sum_{\substack{i,t:\ p_i>0,\ 1\leq t\leq n\\
                        \operatorname{lcm}(i,t)=s}}
                 p_i\gcd(i,t)x_t
                          &&(1\leq s\leq H),\label{sp:rows}\\
 0&\leq x_t\leq \lfloor n/t\rfloor,\qquad
 x_t=0\ \text{if }e\not\mid t
                          &&(1\leq t\leq n).\notag
\end{align}
These bounds are necessary for a quotient of size \(n\), and no product
length can exceed \(in\leq H\). Conversely, any joint solution over all
words specifies a unique multiset of connected types and gives precisely
\(P\times X\cong T\). Taking sizes forces \(|X|=n\), including the
transient states. There is no further size constraint linking the words.

Put \(L=\operatorname{lcm}\{i:p_i>0\}\) and
\(u(t)=t/\gcd(t,L)=\operatorname{lcm}(t,L)/L\).
Since each relevant \(i\) divides \(L\),
\[
              u(\operatorname{lcm}(i,t))=u(t).
\]
Thus \eqref{sp:rows} splits into independent blocks indexed by
\(u=1,\ldots,H\). Each block has at most \(\tau(L)\) variables, where
\(\tau(L)\) is the number of positive divisors of \(L\), since every
index \(t\) in that block has the form \(ud\) with \(d\mid L\).
The same divisor count occurs in the exponent of the explicit
permutation algorithm of Bridoux et al.\ \cite[Theorem~1]{BCPR}.
If $\tau(L)\le p$ for a polynomial bound $p$, the bit length
of $L$ is polynomial too. There are at most $\log_2 p$ distinct
prime factors, and each prime power in $L$ divides some period and
is at most $D$. Compute successive least common multiples by scans.
If desired, reject a violation by stopping on exceeding the above
bit bound or by counting divisors of the resulting integer by a scan.
Enumerate all permitted
tuples in the block and count the ones satisfying every row with
\(u(s)=u\), including zero rows. A block without variables has just
the empty tuple to test. Its count, like every block count, is at most
\((n+1)^{\tau(L)}\) and can be found in polynomial space.

\begin{proof}[Proof of Theorem~\ref{sp:upper}]
By \eqref{sp:reduction}, after the initial zero-count tests,
\(c_A(B)\) is the product of the block counts over all words and
blocks. Existence is equivalent to positivity of every factor, and
uniqueness to every factor being one. Since \(T\) has at most \(H\)
components, there are at most \(H\) words and hence at most \(H^2\) factors.
Every partial product has bit length at most
\[
 K=1+H^2\tau(L)\lceil\log_2(n+1)\rceil .
\]
If \(j\geq K\) return \(0\). Otherwise arrange the factors in a
balanced binary product tree, padding with ones up to a power of two.
For a requested bit \(q\) of a product \(UV\), start with carry zero.
For \(d=0,\ldots,q\), form
\[
 z=\text{carry}+\sum_{a=0}^d
        \operatorname{bit}_a(U)\operatorname{bit}_{d-a}(V).
\]
The bit in column \(d\) is \(z\bmod 2\) and the next carry is
\(\lfloor z/2\rfloor\). There are at most \(K\) terms, so by induction
the carry is at most \(K\). Recompute child bits when needed.
The indices and carry have polynomial bit length and the product tree
has depth \(O(\log(2H))\).

The simulations use polynomial space together. A leaf queries \(T\),
whose multiplicities come from the system \eqref{sp:equation}. Its
entries use candidate comparisons, which query the tree
divisions \eqref{sp:walk} on the original input. No such division
queries \(T\). Thus the comparison and linear algebra routines are
nested only a bounded number of times below the bit computation.
\end{proof}

\subsection{The same algorithm on explicit targets}\label{sp:explicit}

\begin{explicitcorollary}\label{cor:explicit}
For every fixed nonempty finite map $A$, the count $c_A(B)$ can be
computed in deterministic time polynomial in the length of the
successor table of $B$. The degree of the polynomial may depend on $A$.
\end{explicitcorollary}

\begin{proof}
Write $H=|B|$. Return zero if $D$ does not divide $H$ or if some
target period is invisible. We can now store the intermediate
objects in full.
The trees in \eqref{sp:walk} have at most $(h+2)H$ vertices on the
target side, and the divisor trees have constant size. In
Lemma~\ref{sp:root} perform the selection once at each node of each
target tree. Products of two explicit trees have at most the product
of their sizes. Assign integer names to tree types from the leaves upwards by
sorting the lists of child names. Compare components by trying
all rotations of the cycle.

Lemma~\ref{sp:list} gives at most $rH$ candidates of size
$O_A(H^2)$ even before the size check. Thus the local systems and
\eqref{sp:equation} have polynomial dimensions and entries of
polynomial bit length. Use exact Gaussian elimination on these
full-column-rank systems and check consistency, integrality and
nonnegativity. This takes polynomial bit time, since fraction-free
elimination uses minors of polynomial bit length by Hadamard's
bound. A failed local system gives an empty selection at that
node as in Lemma~\ref{sp:root}. The final product tests and the
construction of $T$ also take polynomial time.

Finally $L$ depends only on $A$. In each of at most $H^2$ blocks
we test at most $(H+1)^{\tau(L)}$ tuples. Multiply the counts
directly. The bit bound $K$ above is polynomial in $H$. This gives
polynomial bit complexity for each fixed $A$, with an exponent
that may depend on $A$.
\end{proof}

A block with zero right-hand sides has only the zero tuple as a
solution. Any positive coordinate would contribute to at least one
row of the same block. Such blocks contribute a factor of one and
need no enumeration.

\paragraph{Derivation from earlier results.}
Write $S(F)$ for the set of connected types of $F$, and multiply
supports by taking the union of the connected types in all
pairwise products. Rolland's polynomial-time support algorithm
\cite[Algorithm~4.19 and Lemma~4.20]{rolland} finds the largest
support $S$ satisfying $S(A)S=S(B)$, or reports that none exists.
An actual quotient would supply such a support, and the largest
one contains every connected type that can occur in a quotient.
It has at most $2m_B\sqrt{p_A}$ entries, where $m_B$ counts the
distinct connected types in $B$ and $p_A$ is the largest period
of $A$ \cite[Corollary~4.18]{rolland}.

Keep only types of size at most $H/D$ and solve $AZ_0=B$ over
the rationals on these columns. The system has polynomial size:
each retained type has a product with $A$ of at most $H$ states.
If the system is inconsistent, the count is zero. This step uses
only rational elimination on the support. Rolland's reduction for
the original quotient uses a nonnegative integer system on those
types \cite[Theorems~4.42--4.43]{rolland}.

The maps $A$ and $P$ admit homomorphisms both ways, so exactly
the same connected tests have positive homomorphism counts on
them. Multiplicativity and Lemma~\ref{pre:cancel} give
$AW=0$ if and only if $PW=0$ for every signed rational sum $W$.
This is the signed form of Lov\'asz's cancellation theorem
\cite[Theorem~2]{Ham}. Applying it to the difference of any two
rational solutions shows that $T=PZ_0$ is independent of the
choice of $Z_0$. Applying it to $X-Z_0$ gives $AX=B$ if and only
if $PX=T$. If $T$ has a negative or fractional coefficient, the
count is zero. Otherwise it has $rH/D\le H$ states, by linear
extension of cardinality.

For each cyclic tree word of length $e$, divide the corresponding
periods of $T$ by $e$ and replace each divisor cycle $C_i$ by
$\gcd(i,e)$ copies of $C_{i/\gcd(i,e)}$. The resulting permutation
equations are independent by Section~\ref{sp:words}. Each new
divisor period divides $L$, so the divisor count in the exponent
of the counting algorithm of \cite[Theorem~1]{BCPR} is at most
$\tau(L)$, constant for fixed $A$. Multiplying the counts gives
a second polynomial-time proof for explicit targets.

\section{Hardness with a fixed periodic part}\label{sec:hard}

When \(r\ge 2\), the difficulty of division persists even if the cycles
of the target are known in advance.  We start with a product and move
a few leaves in one branch.  At the first depth where this can affect
a backward walk tree at a periodic state, at most one such tree changes.
The unchanged trees will force any putative quotient to reproduce the
original branch.

\subsection{What the periodic states determine}

Write \(\operatorname{Per}(F)\) for the periodic states of a map \(F\).
Let \(\mathcal W_d(F)\) be the multiset of the rooted tree types
\(U_F^d(v)\) over \(v\in\operatorname{Per}(F)\).  Multiplication of a
multiset by a tree under \(\odot\) acts on each occurrence separately.
If \(Y\) has just one periodic state \(z\), then
\begin{equation}\label{ha:forest}
   \mathcal W_d(A\times Y)=\mathcal W_d(A)\odot U_Y^d(z).
\end{equation}
Indeed, periodic states pair independently, as do backward walks of the
same length.  The multiset \(\mathcal W_d(A)\) cancels by
Lemma~\ref{pre:cancel}, since it is nonempty and every member has
height \(d\).

\begin{lemma}\label{ha:unique}
If \(B\) has exactly \(r\) periodic states, then \(c_A(B)\le 1\).
\end{lemma}
\begin{proof}
Any quotient has just one periodic state, necessarily a fixed point.
It is therefore connected, so the claim follows directly from
Naquin and Gadouleau \cite[Theorem~31]{NG}. We give the short
walk-tree argument to make the recovery step explicit.
By \eqref{ha:forest} and cancellation, any two quotients have isomorphic
backward walk trees at their fixed points at every depth \(d\).
Choose \(d\) greater than both transient heights.  In each tree the
child reached by following the loop backwards is the unique child with
subtree height \(d-1\).  Deleting that entire child subtree leaves the
ordinary rooted tree of the quotient.  Restoring the root loop
recovers the map.
\end{proof}

\subsection{Encoding a quantified computation by two trees}

Use a fully quantified Boolean sentence \(\Phi\) with a prenex prefix
and a Boolean circuit as matrix.  To recall why truth is
\(\mathsf{PSPACE}\)-hard, encode a polynomial-space decider's
configurations by \(p\) bits, with a single accepting configuration
obtained by a cleanup phase.  Here \(p\) is polynomial in the input
length.  A polynomial-size circuit \(R_0(x,y)\) tests whether the
configurations are valid and equal or related by one forward step.
For reachability in at most \(2^{i+1}\) steps use
\[
 R_{i+1}(x,y)=
 \exists z\,\forall u\,\forall v\,
 \bigl( ((u,v)=(x,z)\ \lor\ (u,v)=(z,y))\ \Longrightarrow\
 R_i(u,v)\bigr),
\]
with fresh \(p\)-bit vectors.  The midpoint \(z\) must work for both
halves.  There is only one copy of \(R_i\), and its quantifiers can be
moved to the front since their variables are absent from the antecedent.
Thus \(R_p\) at the initial and accepting configurations has polynomial
size and is constructible in polynomial time.  The bound \(2^p\)
suffices since a shortest accepting computation repeats no configuration.

We use a variant of the Boolean constructions for tree isomorphism
in \cite{JKMT,LM}. The quantifier step with straight and crossed
pairs already appears in Lohrey, Maneth and Peternek
\cite[proof of Theorem~15, Figs.~1--2]{LMP}. We use degrees instead of
labels to distinguish positions and need the two truncations to
agree through the penultimate level. Write \(V|_j\) for truncation of a rooted tree \(V\)
through depth \(j\).  Let \(J_i(V)\), for \(i=1,2\), have a new root
with child \(V\) and \(i-1\) additional leaf children.  Let \(P(V,W)\)
have two children with subtrees \(J_1(V)\) and \(J_2(W)\).
The child degrees distinguish the two positions, and removing one
common leaf from the second position shows that
\[
 P(V,W)\cong P(V',W')
 \quad\Longleftrightarrow\quad
 V\cong V'\ \text{ and }\ W\cong W'.
\]

\begin{lemma}\label{ha:source}
From \(\Phi\) one can construct in polynomial time path-validity
circuits for two unordered rooted trees \(S,T\) with at most two
children per vertex.  Their common height is
\[
 m=D+1+2n_\forall+3n_\exists,
\]
where \(n_\forall,n_\exists\) count the individual quantified bits.
They satisfy \(S|_{m-1}\cong T|_{m-1}\), and \(S\cong T\) exactly
when \(\Phi\) is true.
\end{lemma}
\begin{proof}
Build a pair for each residual sentence.  At a complete assignment
the left tree has a root with one leaf.  The right tree has one leaf
under its root if the matrix is true and two otherwise.  Given pairs
\((S_0,T_0),(S_1,T_1)\) for the two values of the next bit, a universal
quantifier gives the pair
\[
 \bigl(P(S_0,S_1),P(T_0,T_1)\bigr).
\]
For an existential quantifier take two new roots. Each row gives
the two child subtrees of one root, counted with multiplicity.
\[
 \begin{array}{lcc}
   & \text{child 0} & \text{child 1}\\
  \text{first root}  & P(S_0,S_1) & P(T_0,T_1)\\
  \text{second root} & P(S_0,T_1) & P(T_0,S_1)
 \end{array}
\]
Matching within columns works exactly when \(S_1\cong T_1\).
Matching across columns works exactly when \(S_0\cong T_0\).
These exhaust the matchings, giving the required disjunction.
This proves the truth criterion inductively. Each universal step adds two levels
above its input trees and each existential step adds three.  After
deleting the last level the shape depends only on the prefix, since
all bottom tests then reduce to single vertices.  Finally add \(D\)
unary levels above both roots.  These ensure \(m>D\) even for a
short sentence.

To name vertices, number children from zero in the displayed order,
putting an extra leaf last.  The numbers serve only as addresses.
A path of at most \(m\) bits is checked by following the description
from the root.  At \(P\) its first choice gives the assignment bit
and the next choice either enters the indicated subtree or ends at
the extra leaf, allowed only in position one of \(P\).  At a universal
step the side of the pair is preserved.  At an existential step the
choice of child 0 or 1, the incoming side and the assignment
bit determine the new side by the displayed entries. A path may end
at any vertex, and no path continues past a leaf.  At the bottom one
evaluation of the matrix suffices.  This procedure follows a single
path and never expands the pair recursively.
\end{proof}

\subsection{Moving leaves in one branch}

\begin{theorem}\label{ha:hard}
For every fixed \(A\) with \(r\ge 2\), deciding whether \(c_A(B)\)
is positive, equal to one, or odd is \(\mathsf{PSPACE}\)-hard in each
case on interval targets
of size \(H=D2^k\), and on full cubes when \(D\) is a power of two.
The reduction gives \(c_A(B)\in\{0,1\}\), a specified identification
of the periodic part of \(B\) with that of \(A\), and a forward jump
circuit.  It can also supply \(X_0\) and \(B_0=A\times X_0\) such that
\(B\) and \(B_0\) differ at only constantly many successor entries,
in one bit each, and \(B^t=B_0^t\) pointwise for all \(t\ge 2\).
\end{theorem}
\begin{proof}
Take \(S,T,m\) from Lemma~\ref{ha:source} and set \(k=m+3\).
In \(X_0\) use the five addresses \(0,1,2,3,4\) for \(y,u,c,e,w\),
respectively.  The fixed point \(y\) has child \(w\), whose children
are \(c,e\).  Attach \(S\) and the leaf \(u\) under \(c\), and \(T\)
under \(e\).  The roots of \(S,T\) are now at distance three from \(y\).

Use all \(k\)-bit addresses.  A tree vertex has leading bit one, then
a bit choosing \(S\) or \(T\), then the \(m+1\)-bit field
\(0^{m-|p|}1p\) for its valid path \(p\).  Every remaining address
outside the five designated ones is a separate leaf at \(y\).
This gives exactly \(2^k\) states without counting the valid paths.
The height of \(X_0\) is \(k\).

Choose a periodic state \(a_*\) of \(A\), write \(v=A(a_*)\), and
put \(g=|A^{-1}(a_*)|\ge 1\).  Obtain \(B\) from \(B_0\) by making
precisely the \(g\) changes
\[
 B_0(j,u)=(a_*,c)
 \quad\longmapsto\quad
 B(j,u)=(a_*,e)
 \qquad (A(j)=a_*).
\]
The changed states are leaves, and the two parents have the same
successor \(\omega=(v,w)\).  No trajectory can enter a changed state,
so all iterates of order at least two agree.  The periodic states are
still the pairs \((a,y)\) with \(a\in\operatorname{Per}(A)\).
Every state reaches this set within \(k\) steps since \(k>h\).

\paragraph{The branch at \(\omega\).}
Let \(V_0,V\) be the ordinary predecessor trees at \(\omega\) before
and after the change.  Both have height \(k-1=m+2\), as a periodic
first coordinate admits backward walks of every length.  Put
\(Q=U_A^{m+1}(a_*)\).  The only two child subtrees that can change,
at \((a_*,c)\) and \((a_*,e)\), have types
\[
 \begin{array}{lll}
 \text{before} & Q\odot J_2(S), & Q\odot J_1(T),\\
 \text{after}  & Q\odot J_1(S), & Q\odot J_2(T).
 \end{array}
\]
Indeed, moving all \(g\) leaves moves precisely the contribution of
the extra leaf in \(J_2\).  All other children cancel as common
multiset entries.  The degrees \(g,2g\) force the two degree-\(g\)
entries to match.  Cancelling the full-height tree \(Q\) in that
match gives \(S\cong T\).  Conversely this isomorphism suffices to
match both pairs.  One level earlier the same matching always works
by the truncation property of \(S,T\).  Hence
\begin{equation}\label{ha:branch}
 V_0|_{k-2}\cong V|_{k-2},
 \qquad
 V_0\cong V\quad\Longleftrightarrow\quad \Phi\text{ is true}.
\end{equation}
If \(\Phi\) is true, the branch isomorphism extends by the identity
outside the branch, proving \(B\cong B_0\).

\paragraph{Ruling out every other quotient.}
In a backward walk tree at a periodic state, each occurrence of
\(\omega\) at depth \(j\) carries a copy of the branch truncated to
the remaining depth.  These copies are disjoint since \(\omega\) is
transient.  The rest of the tree agrees in the two maps, as all
changed edges lie strictly inside the branch.  For depth \(k-1\)
every copy agrees by \eqref{ha:branch}, since \(j\ge 1\).  At depth
\(k\) only an occurrence with \(j=1\) can differ.  There is exactly
one such occurrence across the periodic roots, at the root
\((A(v),y)\).  Cancelling the other children there, and then the
other periodic roots, gives
\begin{align}
 \mathcal W_{k-1}(B)&=\mathcal W_{k-1}(B_0), \label{ha:short}\\
 \mathcal W_k(B)&=\mathcal W_k(B_0)
 \quad\Longleftrightarrow\quad \Phi\text{ is true}. \label{ha:long}
\end{align}

Suppose \(B\cong A\times Y\).  The sole periodic state \(z\) of
\(Y\) is fixed.  Set \(R=U_Y^k(z)\), \(R_0=U_{X_0}^k(y)\) and
\(P_a=U_A^k(a)\).  By \eqref{ha:forest}, \eqref{ha:short} and
cancellation,
\[
 R|_{k-1}\cong R_0|_{k-1}.
\]
Since \(r\ge 2\), at least one periodic root has an unchanged tree
even at depth \(k\).  Matching this occurrence in the putative
product gives periodic \(a,b\) with
\[
 P_a\odot R_0\cong P_b\odot R.
\]
Truncate at \(k-1\) and cancel the common full-height second factor.
This yields \(P_a|_{k-1}\cong P_b|_{k-1}\).

On all \(D\) states of \(A\), the partitions by the type of
\(U_A^j(x)\) refine with \(j\).  The next partition is determined
by the multisets of predecessor classes in the current partition.
An equality of consecutive partitions therefore persists forever.
Starting with one class there can be at most \(D-1\) strict refinements.
Since \(k-1\ge D\), we have \(P_a\cong P_b\) at full depth as well.
Cancelling in the matched occurrence now gives \(R_0\cong R\).
By \eqref{ha:forest} the full multisets agree, so \eqref{ha:long}
forces truth.  Lemma~\ref{ha:unique} proves the count assertion.

\paragraph{Circuit sizes.}
Let \(s\) be the length of \(\Phi\).  The target address \(i2^k+x\)
uses \(b=k+\lceil\log_2 D\rceil\) bits, with \(0\le i<D\) and
\(0\le x<2^k\).  The high bits use a fixed lookup table.  In
particular the values \(c=2\) and \(e=3\) differ only in the low
bit of the suffix.  If \(D\) is a power of two every \(b\)-bit
address is used.

The successor of a valid nonroot tree address drops the last path
bit by a right shift of its field.  The other cases use the five
designated addresses.  Detecting the first one in the field and
aligning the path by selection among \(m+1\) offsets takes \(O(k^2)\)
bounded fan-in gates.  After alignment, each quantifier occupies a
fixed two or three positions on any continuing path.  The validity
test of Lemma~\ref{ha:source} therefore uses \(O(k^2+s)\) gates,
including length checks, side updates and one copy of the matrix.
This also bounds the successor size up to constants depending on \(A\).

For a \(q\)-bit unsigned exponent \(t\), the jump in \(X_0\) uses
\(\min(t,k)\) since \(X_0^k\) is constant.  For a valid path of
length \(\ell\), shift the field right by \(t\) if \(t\le\ell\).
Steps \(\ell+1,\ell+2\) give the designated parent \(c\) or \(e\)
and then \(w\).  All later steps give \(y\).  The five designated
states and the spare leaves use a fixed table, with step zero always
returning the input.  Test the high bits of \(t\) once and decode the
remaining \(O(\log(k+1))\) bits.  Comparing with the path length and
selecting among \(O(k)\) hardwired shifts of \(k\)-bit words costs
\(O(q+k^2)\) gates in total beyond the validity test.  For \(A^t\),
apply the fixed tables \(A^{2^i}\) conditionally on bit \(i\) of
\(t\).  Successive squaring of constant-size tables and their circuit
implementation both cost \(O_A(q)\).  Pair the outputs and apply
the changed values only for \(t=1\).  Thus a forward jump circuit
uses \(O_A(q+k^2+s)\) gates and is constructible in polynomial
time for any polynomially bounded \(q\), in particular \(q=b\).
The construction also works without the jump circuit.
\end{proof}

\subsection{One periodic state when the height can grow}

A path with every edge pointing towards its loop gives the complementary
case. The divisor in this subsection varies with the input.

\begin{theorem}\label{ha:path}
Let $A$ be the path $a_h\to\cdots\to a_0$ with a loop at $a_0$,
given by an explicit table. Division is PSPACE-complete even on
full cubes with a supplied comparison product $B_0=A\times X_0$
such that $B$ differs from $B_0$ in exactly one output bit at just
one input. Both targets have a single fixed point and no other cycle,
have height $h$ and satisfy $B^i=B_0^i$ as labelled maps for $i\ge2$.
The same holds for uniqueness and parity, with forward jumps supplied.
\end{theorem}

\begin{proof}
Membership follows from Theorem~\ref{sp:upper} since all periods of
$A$ are one. In Lemma~\ref{ha:source} omit the final $D$ unary levels,
then add the least number of unary levels making $m=h-2$ with $h\ge4$
and $h+1$ a power of two. This defines a polynomially bounded $h$.
For $i=3,4$ use the same notation $J_i(W)$ for a new root with
child subtree $W$ and $i-1$ additional leaves.

Take a fixed point $y$ with two children $c,e$ carrying
$J_4(S),J_3(T)$ respectively, and additional leaf children as needed.
This defines $X_0$. Give $y,c,e$ addresses $0,2,3$ respectively so $c,e$ differ
in one bit.
Reserve five more addresses for the leaves under $c,e$.
Two further disjoint blocks of $2^{m+1}$ addresses each encode the
two trees by a leading one and a path, left-padded by zeros.
Every unused address in a sufficiently large cube gives a leaf of $y$.
Pick one leaf $u$ under $c$ and change the single transition
\[
           (a_2,u)\longmapsto(a_1,c)
       \quad\text{to}\quad
           (a_2,u)\longmapsto(a_1,e).
\]
The changed vertex has no predecessors and both successors have
the same image. All distances to the fixed point are preserved.
The targets have height $h$, so jumps take at most $h$ steps before
stabilizing.

In $B_0$ the two ordinary branches at $(a_1,c),(a_1,e)$ are
$J_4(S),J_3(T)$ since the path coordinate has exactly one predecessor
at each required step. In $B$ they become $J_3(S),J_4(T)$.
No other branch changes. The two targets are therefore isomorphic
through distance $h-1$, since $S|_{m-1}\cong T|_{m-1}$.
If $S\cong T$, the whole targets are isomorphic.

Conversely, suppose $B\cong A\times X$. By periodic state counts,
$X$ too has just one periodic state, a fixed point. For such a map
$Y$ let $V(Y)$ be the sum of child types in the depth-$h$ walk
tree at its fixed point, including the loop child. Put
$Z=V(X)-V(X_0)$ and $P=U_A^{h-1}(a_0)$. The loop child at the
target root sees only the unchanged truncation. Also $V(A)$ consists
of $P$ and the path unit. Pairing predecessor walks gives
\[
 [J_3(S)]+[J_4(T)]-[J_4(S)]-[J_3(T)] = Z+P\odot Z .
\]
Here brackets denote individual tree types. If $S\not\cong T$,
the left side has nonzero terms at both root degrees three and four
and nowhere else. A leaf coefficient in $Z$ would double, so it
vanishes. Let $m_0,M_0$ be the least and greatest remaining degrees
in $Z$, necessarily positive. The degree of $P$ is two. On the right
the least degree is $m_0$ and the greatest is $2M_0$, since
multiplication by $P$ is injective by Lemma~\ref{pre:cancel}.
This gives $3=m_0\le M_0=2$, a contradiction.
Lemma~\ref{ha:unique} gives the count assertion.
\end{proof}

\section{Divisors with one periodic state}\label{sec:local}

Suppose \(r=1\), and denote the unique periodic state of \(A\) by \(o\).
It is a fixed point, and \(A^h\) is constant with value \(o\).
If \(h=0\), then \(A\) has just one state and \(B\) itself is the unique
quotient up to isomorphism.  For \(h\ge 1\) we first describe how to
recover the quotient using only backward walks of length at most \(h\).
All arguments in the reconstruction also work with any larger
height bound. In particular we may take \(h\) to be a fixed bound
with \(A^h\) constant, even when both maps are given by circuits.
The state \(o\) is then found by iterating from any state.

\subsection{Reconstruction on the image}\label{lo:reconstruction}

Write \(\tau_t\) for truncation at depth \(t\), and \(\mathcal C(T)\)
for the multiset of rooted subtrees at the children of the root of \(T\).
All multiset comparisons are by isomorphism type, with multiplicity.
We apply \(\tau_t\) to multisets by truncating each occurrence.
Global multiset criteria for realizing truncated forests by partial and
total systems appear in \cite[Theorems~3.48--3.49]{GRRV}.
Here the target determines the edges on a subset of the quotient, so
we must account for the incoming edges at each of its vertices separately.

\begin{proposition}\label{lo:local}
Let \(h\ge 1\) and \(J=\operatorname{im} B^h\).
Then \(A\) divides \(B\) if and only if there are rooted trees \(Q_y\)
of height \(h\), one for each \(y\in J\), satisfying
\begin{align}
 U_B^h(y)&\cong U_A^h(o)\odot Q_y, \label{lo:division}\\
 \mathcal C(Q_y)&\supseteq
   [\,\tau_{h-1}Q_z \mid z\in J,\ B(z)=y\,]. \label{lo:edges}
\end{align}
These conditions determine a unique quotient up to isomorphism whenever
one exists.
\end{proposition}

\begin{proof}
For any map \(F\), put \(I=\operatorname{im} F^h\).
This set is forward invariant.  Every vertex outside \(I\) enters it
within \(h\) steps and has no backward walk of length \(h\).
Consequently the restriction \(F|_I\) and the trees \(U_F^h(y)\) at
\(y\in I\) determine \(F\).  Indeed, at \(y\) subtract from the child
multiset one \(U_F^{h-1}(z)\) for each predecessor \(z\) in \(I\).
The remaining children carry the complete trees of outside predecessors.
These trees are disjoint, since each outside vertex has a unique first
edge into \(I\), and together they account for every outside vertex.

In \(A\times X\) the \(h\)-th image is
\(\{o\}\times\operatorname{im}X^h\).  Identifying it with \(J\) under
an isomorphism to \(B\), take \(Q_y\) to be the depth-\(h\) walk tree
at the corresponding vertex of \(X\).  Pairing walks coordinatewise
gives \eqref{lo:division}, and the edges within the image give
\eqref{lo:edges}.

Conversely, retain \(B|_J\) and attach at each \(y\) disjoint copies of
the trees left after subtracting the right side of \eqref{lo:edges},
directing edges towards \(y\).  Call the resulting map \(X\).
For \(0\le i\le h\), simultaneous induction over all \(y\in J\) gives
\(U_X^i(y)\cong\tau_i Q_y\).  At depth zero this is immediate.
At depth \(i>0\) each edge from \(z\in J\) supplies precisely the
removed child truncated at \(i-1\), by the induction hypothesis.
Thus each \(y\in J\) has a backward walk of length \(h\), while each
new vertex has backward height at most \(h-1\).  Hence
\(\operatorname{im} X^h=J\).
Now \(A\times X\) agrees with \(B\) on the \(h\)-th image under
\((o,y)\leftrightarrow y\), and \eqref{lo:division} identifies the
walk trees there.  The reconstruction just proved gives \(A\times X\cong B\).
Finally cancellation in \eqref{lo:division} by Lemma~\ref{pre:cancel}
fixes every \(Q_y\), and the same reconstruction fixes \(X\).
\end{proof}

In particular \(c_A(B)\in\{0,1\}\).  Existence, uniqueness and parity
coincide throughout this section, and every higher bit vanishes.

\subsection{A short inverse for a varying divisor}\label{lo:short}

We need a uniform way to divide multisets of trees. Even the
divisor list may be exponentially long. We first prove the algebraic
fact that makes a short computation possible. Its proof assigns numbers
to trees. The algorithm will never compute these numbers.

Write $M_t$ for the monoid of rooted tree types of height exactly
$t$ under $\odot$. The path of length $t$ is its unit because it
has exactly one node at each depth. By
Lemma~\ref{pre:cancel} this monoid embeds in its fraction group.
Equality of fractions means equality after cross multiplication.
We use convolution on finite rational sums of elements in that group,
writing $[u]$ for a unit mass at $u$.

\paragraph{A height-one example.}
At height one, $[q]$ denotes the star with $q$ leaves for positive
integer $q$. In the fraction group, the same notation denotes a
positive rational degree. Products multiply degrees.
Take $F=[1]+[2]$ and $T=[3]+[6]$. A possible quotient degree
must be the ratio of a target degree to a divisor degree, so
$V=\{3/2,3,6\}$. Factor $F=[2]([1]+[1/2])$. Dividing $T$ by
$[2]$ gives $[3/2]+[3]$. To undo the factor $[1]+[1/2]$, use
the first three terms of the geometric series with ratio $-[1/2]$:
\[
 ([3/2]+[3])\bigl([1]-[1/2]+[1/4]\bigr)=[3]+[3/8].
\]
The term at $3/8$ lies outside $V$, as do the terms from any
further powers of $1/2$. Reading only the coefficients on $V$
recovers the three-leaf star, which gives $T$ on multiplication
by $F$. Lemma~\ref{lo:leading} supplies a leading type and a
cutoff such that the remainder has no term at any key in $V$.

\begin{lemma}\label{lo:leading}
For fixed $t$ let $F,T$ be nonempty multisets of members of $M_t$,
each having at most $N$ occurrences. Every node has at most $N$
children. Write
\[
           V=\{v/e:v\in T,\ e\in F\}.
\]
There is an integer $L$ polynomial in $\log(2N)$, computable from
$N,t$ alone, with the following property. For every nonempty sublist
$F'$ of $F$, some type $a$ in $F'$ satisfies
\begin{equation}\label{lo:cert}
 u\,e_1\cdots e_{L+1} \ne u'\, a^{L+1}
 \quad\text{for all }u,u'\in V
 \quad\text{and all }e_i\in F'\text{ with }e_i\ne a .
\end{equation}
The letters may repeat. The same bound works at each smaller depth.
\end{lemma}

\begin{proof}
We first construct a multiplicative map into tuples of positive
integers with a polynomial bound on their binary lengths. We require
injectivity only on the types in $F$. For $0\le j\le t$, form a family
$\mathcal A_j$ by taking every node of every tree in $F$ whose subtree
reaches height $j$, and truncating that subtree at depth $j$. Keep
one copy per type. Each family has size at most
$M=N(t+1)N^t$. Both the depth-$j$ truncation of a member of
$\mathcal A_{j+1}$ and its full-height child trees belong to
$\mathcal A_j$.

Let $\ell(x)$ denote binary length for a positive integer.
Inductively construct $\Phi_j$ on all of $M_j$, with coordinatewise
multiplication, injective on $\mathcal A_j$. Require a bound $B_j$
on the \emph{sum} of the coordinate bit lengths on any tree with
branching at most $N$. Start with $\Phi_0=(1)$ and $B_0=1$.

For a positive integer tuple $x$, let $\nu_p(x_i)$ be the exponent of
the prime $p$ in coordinate $i$ and use the monomial
\[
                   m(x)=\prod_{i,p} X_{i,p}^{\nu_p(x_i)} .
\]
Keep a variable only for each pair occurring in the factorizations
of the vectors on $\mathcal A_j$, setting the rest to one. The map
$m$ still respects all products. On the chosen vectors its monomials
are distinct by unique factorization and have total degree at most $B_j$.
For $W\in M_{j+1}$ put
\[
       P_W(X)=\sum_{\substack{U\text{ child tree of }W\\
                             \operatorname{ht}(U)=j}}
                        m(\Phi_j(U)),
\]
retaining all occurrences. Within $\mathcal A_{j+1}$ different
multisets of height-$j$ children give different polynomials.

There exists a common assignment of integers from $1$ to
$K=M^2B_j+1$ preserving all these distinctions. By the Schwartz--Zippel bound a nonzero
polynomial of total degree at most $B_j$ vanishes with probability
at most $B_j/K$ at independent uniform choices from this set.
For degree $k$ in the last variable, its leading coefficient vanishes
with probability at most $(B_j-k)/K$ by induction, and otherwise
there are at most $k$ bad choices of that variable. Apply the union
bound to fewer than $M^2$ differences.

Fix such an assignment and set
\[
              \Phi_{j+1}(W)=(\Phi_j(\tau_j W),\,P_W(X)).
\]
The new coordinate is positive and multiplicative, since the
height-$j$ children of a product are precisely the pairs of
height-$j$ children. To see injectivity on $\mathcal A_{j+1}$,
the earlier coordinates determine $\tau_j W$ there, and the last
determines the multiset of height-$j$ children. For $j>0$, subtract
their truncations at depth $j-1$ from the child forest of $\tau_j W$
to obtain exactly the shorter children. At $j=0$ there are none.
For any tree with branching at most $N$, the new coordinate is at
most $N K^{B_j}$. Thus we may take
\[
                B_{j+1}=B_j+\ell(N)+B_j\ell(K).
\]
Since $\ell(K)=O_t(\log(2N)+\log(2B_j))$, this is polynomial in
$\log(2N)$ at every fixed depth.

Finally let $e(W)$ be the vector of all prime exponents of $\Phi_t(W)$,
indexed by coordinate and prime. This is additive under multiplication,
and its Euclidean norm is at most its coordinate sum, hence at most
$B_t$ for our trees. Among the types of $F'$ choose $a$ maximizing
$\|e(a)\|$. The additive integer score
$\omega(W)=\langle e(a),e(W)\rangle$ is between $0$ and $B_t^2$ on the
two original lists. For any other type $W$ in $F'$,
\[
  2(\omega(a)-\omega(W))=
  \|e(a)\|^2-\|e(W)\|^2+\|e(a)-e(W)\|^2>0 .
\]
Extend the score to fractions by subtraction. On $V$ it lies between
$-B_t^2$ and $B_t^2$, and each ratio $e_i/a$ from
\eqref{lo:cert} decreases it by at least one. Thus $L=2B_t^2$
suffices. Using the same bound $M$ and the same number of iterations
in computing $B_t$ also works for smaller depths.
\end{proof}

The finite grid may have far too many coordinates to describe.
What we use from the proof is just the polynomial length in
\eqref{lo:cert}. The condition itself only compares products of trees.

\begin{lemma}\label{lo:series}
Under the hypotheses of Lemma~\ref{lo:leading} choose a nonempty
sublist $F'\subseteq F$, a nonempty sublist $T'\subseteq T$,
and \emph{any} occurrence passing \eqref{lo:cert}. Write
$F'=c[a]+R$ with $c$ the full multiplicity of $a$. Form the signed sum
\begin{equation}\label{lo:inverse}
       I(F',T')=\frac{T'}{c[a]}
              \sum_{j=0}^{L}\left(-\frac{R}{c[a]}\right)^j .
\end{equation}
If $F'G=T'$ for a nonnegative multiset of fractions $G$, its
support lies in $V$, and its coefficients on $V$ coincide with
those of $I(F',T')$.
\end{lemma}
\begin{proof}
Every positive atom $u$ of $G$ gives an occurrence of $eu$ on the
target side for every $e\in F'$. Substituting $T'=F'G$ into
\eqref{lo:inverse} gives $G-G(-R/(c[a]))^{L+1}$. No term of the
remainder can land in $V$, by \eqref{lo:cert}.
\end{proof}

\subsection{Testing the local conditions at height at least two}

\begin{proposition}\label{lo:upper}
For fixed $h\ge2$ put $d=h-1$. Given two successor circuits with
$A^h$ constant, division by $A$ belongs to
$\mathsf{coNP}^{\mathsf{PP}^{E_d}}$.
\end{proposition}

\begin{proof}
Put $N=\max(D,H,2)$, where $D$ and $H$ now both come from the input.
All state addresses have $O(\log N)$ bits. We describe how to certify
a failure. The issue is that even the tree we divide by may have
exponentially many distinct child types.

\smallskip
\noindent\textit{Child lists at all depths.}
In a local call we must divide $U_B^s(y)$ by $U_A^s(x)$, both
of height $s\le h$, seeking a tree of height $s$. At $s=0$ accept.
For $0\le t<s$ form the lists $T_t,F_t$ of all children reaching
depth $t$ below the child, truncated there, in the target and
divisor respectively. Each is a nonempty multiset on $M_t$.
If $G_t$ is the corresponding list for a quotient, then
\begin{equation}\label{lo:lists}
 F_t G_t=T_t\quad(0\le t<s),\qquad
 G_t\supseteq\tau_t G_{t+1}\quad(0\le t<s-1).
\end{equation}
A pair reaches depth $t$ exactly when both entries do.
Conversely, from nonnegative integral lists of actual types
satisfying \eqref{lo:lists}, take $G_{s-1}$ for the tallest children
and $G_t-\tau_t G_{t+1}$ for those of height exactly $t<s-1$.
The tallest list is nonempty since $T_{s-1}$ is nonempty.
These reconstruct the required lists by telescoping. The same
differences determine the target from its lists, proving sufficiency.

\smallskip
\noindent\textit{Recovering coefficients only where needed.}
For each $t$ use Lemma~\ref{lo:leading} with $F_t,T_t$ and write
$V_t$ for its set of fractions. Choose a passing occurrence in $F_t$
and write $I_t=I(F_t,T_t)$. Define a candidate $G_t$ by using
$I_t$ on $V_t$ and zero elsewhere. Write $I_t(u)$ for the coefficient
at $u$. Test the following conditions.
\begin{enumerate}
\item For every $u\in V_t$, $I_t(u)$ is a nonnegative integer.
\item For every $u\in V_t$ with $I_t(u)>0$ and every $e\in F_t$,
      $eu$ occurs in $T_t$.
\item At every $v$ occurring in $T_t$, require
      $\sum_{e\in F_t} I_t(v/e)=T_t(v)$, summing over occurrences.
\end{enumerate}
The second test excludes extraneous product terms. In the third,
every argument already belongs to $V_t$, so we may count directly
from \eqref{lo:inverse} without testing membership in its support.
Together the tests enforce $F_tG_t=T_t$ in the fraction group.
They imply nonemptiness since $T_t$ is nonempty. To require genuine
types, for each $u=v/e\in V_t$ with $I_t(u)>0$ require division of
the actual child tree $v$ by $e$. This is a smaller local call at
height $t$. Cancellation makes it equivalent to realizability of
the fraction by a tree in $M_t$.

\smallskip
\noindent\textit{Comparing adjacent levels.}
Summing all coefficients of the formal inverse after truncation
would risk counting terms from outside the certified set. Instead
truncate the \emph{equation}. Take
$F'_t=\tau_t F_{t+1}$ and $T'_t=\tau_t T_{t+1}$, both nonempty
sublists of $F_t,T_t$. Choose a passing occurrence in $F'_t$
using the original $V_t$ in \eqref{lo:cert}. Once the full equations
hold, we have $F'_t(\tau_t G_{t+1})=T'_t$ by multiplicativity
of truncation, which extends to fractions. By Lemma~\ref{lo:series}
the required comparison is exactly
\[
        I_t(u)\ge I(F'_t,T'_t)(u) \qquad(u\in V_t).
\]
Thus all the tests pass for every passing choice if the quotient
exists. If all tests pass, actual lists giving the quotient have
been recovered.

At the initial call for $y\in J$ use $x=o$ and $s=h$.
To check \eqref{lo:edges} compare $I_d$ on $V_d$ with
\[
   \left[\, U_B^d(z)/U_A^d(o)
             \ \middle|\ z\in J,\ B(z)=y\,\right].
\]
The right-hand keys all belong to $V_d$, because $o$ is a loop
predecessor and $z$ admits a backward walk of length $h$.
When the local divisions hold these are exactly the required
truncations. Otherwise a local failure already suffices.

\smallskip
\noindent\textit{Oracle costs and quantifiers.}
A child occurrence has one state address. Its successor and range
are checked directly. Reaching the specified depth is existence of
a backward walk, decided by negating an $E_1$ comparison of a witness
star to the empty star. The same applies to membership in $J$.
For the projected lists test reach to $t+1$ but use trees truncated
at $t$. No multiplicity from witness choices is introduced.
Compare fractions by cross multiplication. A product of polynomially
many depth-$t$ walk trees uses tuples of state addresses at each
step. Circuit checks of the predecessor equations and ranges in
each coordinate give a valid query to $E_d$ without increasing
the depth.

Guess an actual occurrence for each leading type used on a failure
branch. A violation of \eqref{lo:cert} is witnessed by two pairs
of occurrences for $u,u'$ and $L+1$ letters, all checked using
$E_d$, including their inequality to $a$. A $\mathsf{PP}^{E_d}$
threshold query thus checks absence of violations, by testing
$1-2W>0$ for the number $W$ of violating tuples. Reject bad
guesses, which never count as evidence of nondivision. At least
one passing choice always exists. Find $c$ by threshold search
counting all occurrences of its type.

After scaling \eqref{lo:inverse} by $c^{L+1}$ the terms are
\[
       \frac{v e_1\cdots e_j}{a^{j+1}},
       \qquad (-1)^j c^{L-j},\qquad 0\le j\le L,
\]
with one target occurrence $v$ and an ordered word of nonleading
factor occurrences. Use one canonical padding for unused letters.
Comparing the term to a specified key and expanding the absolute
weight by a copy index gives a $\mathsf{GapP}^{E_d}$ coefficient.
The third test adds just one factor occurrence to the signed sum.
There are at most $(L+1)N^{L+2}$ terms even then, and all scaled
weights are at most $N^L$. Scales, signed sums and pairwise cross
products have $O((L+1)\log N)$ bits. Binary search by
$\mathsf{PP}^{E_d}$ thresholds recovers the exact integers. Check
integrality by division with remainder. The support query in the
second test is another threshold query, made outside the sums.

Finally guess $y\in J$ and a failed test, supplying keys through
their actual occurrences. A failure at a recursive division needs
only one descending chain of calls, verifying that the coefficient
requiring each call is positive. Its length is at most $h$. Neither
another division test nor a threshold query occurs inside a counted
sum. A successful instance admits no such failure branch for any
passing choices, and an unsuccessful one admits one by the preceding
equivalences. In particular there is no need to coordinate leading
occurrences across different branches. On a valid call,
Lemma~\ref{lo:series} gives the same coefficients on the required
keys for every passing choice. This proves the claimed upper bound.
\end{proof}

\subsection{An oracle normal form}

For background on majority normal forms, including Tor\'an's
characterization of $\mathsf{PP}^{\mathsf{NP}}$ and the
two-level majority case, see \cite[Lemmas~2.2--2.3]{FMM}.
We give the transcript argument for the oracles needed here.

\begin{lemma}\label{lo:normal}
For any oracle \(O\) and language \(L\in\mathsf{coNP}^{\mathsf{PP}^O}\)
there is a predicate \(P\in\mathsf{PP}^O\) such that
\[
 x\notin L \quad\Longleftrightarrow\quad \exists z\ P(x,z).
\]
The length of \(z\) and the number of random bits for the strict
majority defining \(P\) can be fixed polynomial functions of \(|x|\).
\end{lemma}

\begin{proof}
In a machine for the complement, let \(z\) specify an outer
nondeterministic path and the claimed accepting counts \(a_i\) for its
successive oracle queries.  Simulate using those counts to decide
strict majorities.  The queries \(q_i\) are then determined by \(x,z\).
For the true accepting count \(N(q_i)\) of the inner machine with
oracle \(O\), form
\[
 G(x,z)=[\,\text{outer path rejects}\,]
             +\sum_i \bigl(N(q_i)-a_i\bigr)^2 .
\]
Set \(G=1\) on malformed records.  Polynomial bounds on query lengths,
random bits and the number of queries give polynomial record length,
using one extra bit to represent a count equal to the full path
count and zero padding for unused fields.
This is a nonnegative \(\mathsf{GapP}^{O}\) function.  Indeed, encode
\(a_i\) by indices below it, expand each square with independent
choices for the two factors, and multiply their signs.
Thus \(P(x,z)\) can test \(1-2G(x,z)>0\) by strict majority, padding
the indices of the signed sum to fixed length with invalid encodings
contributing zero.
Some record gives \(G=0\) exactly when a true accepting outer path
exists.
\end{proof}

\subsection{Constant divisors}\label{lo:constant}

\begin{proposition}\label{lo:one}
If \(h=1\), division by \(A\) is
\(\mathsf{coNP}^{\mathsf{PP}^{\mathsf{NP}}}\)-complete under
polynomial-time many-one reductions.
\end{proposition}

\begin{proof}
Here \(A\) is constant and \(D\ge2\).  Write \(I=\operatorname{im}B\),
\(n_y=|B^{-1}(y)|\) and \(i_y=|B^{-1}(y)\cap I|\).
The local trees are stars, so Proposition~\ref{lo:local} reduces to
\begin{equation}\label{lo:fibres}
 D\mid n_y,\qquad D i_y\le n_y\qquad\text{for every }y.
\end{equation}
Indeed the quotient degree at \(y\in I\) is \(n_y/D\), and the
prescribed edges use \(i_y\) of its children.  Both counts vanish
outside \(I\).  Guessing \(y\), one obtains the two counts by binary
search on \([0,H]\) with \(\mathsf{PP}^{\mathsf{NP}}\) threshold
queries, since membership in \(I\) has a predecessor as witness.
All address tests restrict states to \([0,H)\).  This gives the
upper bound.

\paragraph{Why both conditions matter.}
For a constant two-state divisor, take $s$ fixed, send $u,v,t$ to
$s$, send $a,b$ to $u$, and send $c,d$ to $v$. All fibre sizes are
even. But the image is $\{s,u,v\}$ and all three of its states map
to $s$, so $i_s=3>n_s/2=2$. Exchange the destinations of $v$ and
$a$. Every fibre size stays the same, whereas $i_s=2$, $i_u=1$
and $i_v=0$. Division now succeeds, with a four-state path ending
in a loop as quotient.

\paragraph{Lower bound.}
For hardness apply Lemma~\ref{lo:normal} with an NP-complete oracle.
We first write the majority predicate as
\begin{equation}\label{lo:majority}
 P(x,z)\quad\Longleftrightarrow\quad
 \bigl|\{u\mid \exists v\ R(x,z,u,v)\}\bigr|>U/2,
\end{equation}
where \(R\) is deterministic polynomial time and \(U\ge2\) is the
number of strings \(u\).  All lengths are fixed given \(|x|\).
To see this, use \(M\ge2\) equiprobable paths for the majority
machine and \(T\) possible fixed-length transcripts per path, both
powers of two.  A correct transcript supplies each oracle answer
and the lexicographically least witness for every yes answer, with
zero padding elsewhere.  There is exactly one correct transcript
per path.  Incorrectness has an NP certificate.  A simulation detects
syntactic errors and invalid witnesses, and a smaller witness or a
witness for a claimed no certifies the remaining errors.
Consequently the predicate that the transcript is incorrect or the
simulation accepts is in NP.  It holds on \(MT-N_{\rm rej}\) pairs,
where \(N_{\rm rej}\) counts truly rejecting paths.
Add a second block of \(MT\) indices with \(M/2\) unconditional
successes.  The resulting \(U=2MT\) indices give \eqref{lo:majority}
because the success count exceeds \(MT\) exactly when
\(N_{\rm rej}<M/2\).  Use \(v\) for the padded NP certificate.

Let \(Z\) and \(V\) be the numbers of strings \(z\) and \(v\).
Construct a fixed point \(s\) and one state \(y_z\) mapping to \(s\)
for each \(z\).  Add leaves at \(s\) to give it \(D(1+Z)\)
predecessors including its loop.  Give \(y_z\) the \(U\) predecessors
\(p_{zu}\), one further predecessor \(g_z\), and enough leaves to
make its fibre size \(D(U/2+1)\).  This is possible since
\(D(U/2+1)\ge U+1\).  Give \(g_z\) a permanent group of \(D\) leaf
predecessors.  For each triple \((z,u,v)\) add \(D\) leaves pointing
to \(p_{zu}\) if \(R(x,z,u,v)\) holds and to \(g_z\) otherwise.

Each \(p_{zu}\) and \(g_z\) has only leaf predecessors, in multiples
of \(D\).  At \(s\) the image predecessors are \(s\) and the \(y_z\).
Thus only the inequalities at the \(y_z\) can fail, and
\[
 i_{y_z}=1+\bigl|\{u\mid \exists v\ R(x,z,u,v)\}\bigr|.
\]
By \eqref{lo:majority} the inequality at \(y_z\) fails precisely
when \(P(x,z)\) holds.
By Lemma~\ref{lo:normal} the constructed target is divisible exactly
when \(x\in L\).

Counting states by their successor fibres gives the unpadded size
\[
 H_0=D\bigl(1+Z+Z(U/2+1)+Z+ZUV\bigr).
\]
Choose the least \(k\) with \(2^k\ge H_0/D\) and add
\(D2^k-H_0\) leaves at \(s\).  This preserves \eqref{lo:fibres}.
All block lengths are independent of \(R\) and have
\(O(1+\log Z+\log U+\log V)\) bits for fixed \(D\).
Use consecutive blocks for the indicated kinds of states and
lexicographic tuple indices within them.  Comparisons, subtraction
and division with remainder decode the indices, and only the triple
blocks require evaluating \(R\) to select a parent.  These operations
give a polynomial-time construction of the successor circuit on
\([0,D2^k)\), a full cube whenever \(D\) is a power of two.
The target is connected with a single fixed point and height three.
\end{proof}

The same reduction also gives a connected target of height two if
the cycle length may vary.  Put \(s\) and the \(y_z\) on one cycle
in index order.  At each \(y_z\) the cycle predecessor replaces \(g_z\).
Omit the permanent groups and the original leaves at \(s\).
Send all unsuccessful triple groups to \(s\), and give \(s\)
\(D-1\) further leaf predecessors.  The tests at the \(y_z\) are unchanged,
and \(s\) passes since its only image predecessor is on the cycle.
The new size before padding is \(D(1+Z(U/2+1)+ZUV)\), so the same
padding works.  Both versions admit polynomial-size circuits for
binary iterates.  After at most three successor steps it suffices to
reduce the remaining exponent modulo the cycle length.

\section{One construction for every height at least two}\label{sec:dom}

The lower bound must work for every shape of the fixed divisor. We first
remove all oracle calls from a signed counting problem. The result is a
comparison of two lists of trees. We then implement that comparison by
extending selected branches of a single map. Unused addresses become
ordinary leaves. This allows even the height-two construction to use
just one connected component.

\subsection{Multiset containment}

For a fixed $d\ge1$ let $\mathrm{Dom}_d$ ask if a supply list of trees
contains a demand list, with multiplicity up to rooted isomorphism.
Both lists have polynomial-bit occurrence indices, validity circuits,
and uniform prefix circuits as in $E_d$. Throughout this section the
order of magnitude of a bit length is measured in the size of the
starting input. In particular a list can be exponentially long.

\begin{proposition}\label{do:dom}
For every fixed $d\ge1$, $\mathrm{Dom}_d$ is complete for
$\mathsf{coNP}^{\mathsf{PP}^{E_d}}$.
\end{proposition}

\begin{proof}
For membership guess a demand occurrence and compare its two frequencies
by a signed count with oracle $E_d$. A frequency deficit witnesses failure.

For hardness we give the details of three operations. All allow equal
types in different slots. In particular two indices representing
isomorphic trees still count twice.

\smallskip
\noindent\textit{Encoding keys at the same depth.}
At positive depth a tag $j$ in $0,\ldots,\lambda-1$ can be put on a
tree by making $\lambda$ copies of each child subtree and adding $j$
leaves at the root. The root degree modulo $\lambda$ gives the tag.
Deleting that many leaves and dividing the remaining multiplicities
by $\lambda$ recovers the type. This works even for a singleton tree.

For depth $t\ge2$ encode a tuple by pooling the child forests of its
entries at one root, tagging each child tree by the entry index.
Use a common arity and fixed positions. Even empty forests can be
recovered. A uniformly described tuple of exponential arity is allowed
since the tag needs only the logarithm of the arity in bits.
For $t=1$ we only need polynomially many entries. Pack their star degrees
into a single integer using a common power-of-two base larger than any
degree. A star of the resulting degree has addresses consisting of a
digit index, a valid child in that digit and a copy number below the
place value. Numeric keys can themselves be stars.

One more operation will handle exponentially many equalities at once.
Given a uniform family of comparisons $(S_i,V_i)$ at depth $t\ge1$,
we can construct types $R_i$ and a common $R_*$ of the same depth bound with
\[
             R_i\cong R_* \quad\Longleftrightarrow\quad S_i\cong V_i .
\]
For $t\ge2$, take the tuple of all $V_j$ for $R_*$ and change just
entry $i$ to $S_i$ for $R_i$. Use a fixed singleton at invalid slots.
For $t=1$ take $R_*$ of degree $M$, the common number of available child
slots, including invalid ones. Give $R_i$ the valid slots of $S_i$ and
the invalid slots of $V_i$ as disjoint children. Its degree is
$M+\deg S_i-\deg V_i$.

\smallskip
\noindent\textit{Signed expressions.}
By Lemma~\ref{lo:normal}, membership in a language in the displayed
class amounts to a universal nonnegativity test on a
$\mathsf{GapP}^{E_d}$ function with a polynomial-bit key $z$. Indeed
the complementary strict majority gives a positive gap, so take its
negative. Write this function as a sum over signed paths. Along
a path guess the answers to its successive oracle queries, simulating
the path with these answers. For comparison indicator $e$ multiply
the sign by $e$ for a claimed yes, and by $1-e$ for a claimed no.
With canonical padding just the correct transcript contributes.
Expand the latter factors by a subset choice, with sign given by its
parity. Each resulting product is a conjunction of polynomially many
positive comparisons and therefore one equality of tuple types.
Use an equal pair for an empty product, and evaluate malformed
queries directly by their stipulated value.

We have thus reduced membership to inequalities of the form
\begin{equation}\label{do:signed}
       \sum_{i:\,K_i\cong K} w_i\,[S_i\cong V_i]\ \ge 0
                      \qquad\text{for all keys }K .
\end{equation}
The data are uniformly circuit-described, the $w_i$ are signed
polynomial-bit integers, and the initial keys encode $z$. We allow
tree keys of depth at most $d$ and comparison trees of depth at most
$t$, initially $t=d$.

\smallskip
\noindent\textit{Removing filters.}
Let $t>0$. At occurrence $i$ pool the children of $S_i,V_i$, assigning
signs $\sigma_u=1,-1$ according to origin. For the rooted subtree
$W_u$ at child $u$, the integer
\[
 g_i=\sum_{u,v}\sigma_u\sigma_v[W_u\cong W_v]
    =\sum_\tau \bigl(m_{S_i}(\tau)-m_{V_i}(\tau)\bigr)^2
\]
is zero exactly when the comparison holds. Here $m$ counts children
of type $\tau$ and the first sum uses ordered pairs with repetition.
Make the following new list at keys $(K_i,R_i)$ using the common
template above.
\begin{itemize}
\item Include $w_i$ unconditionally. Use two equal singleton trees for its
comparison at the next round.
\item Only for $w_i<0$, include $|w_i|\sigma_u\sigma_v$ with filter
      $[W_u\cong W_v]$ for every such pair.
\end{itemize}
At keys with last entry $R_*$, the corrections sum to zero and we
obtain exactly~\eqref{do:signed}. At all other keys each negative
term now contributes $w_i+|w_i|g_i\ge0$. Every positive term there
is harmless. Even collisions between different false comparisons
cannot create a spurious deficit.

The depth of the filters decreases by one. At zero all comparisons
of valid roots hold. After the fixed number of steps, encode the
keys as single types and make $|w_i|$ supply or demand copies according
to sign. All addresses have polynomial length. A new selector for
the unconditional term or two child indices suffices in one step.
The template for a long tuple needs only an index and the uniform
circuit for a single entry. At each step a polynomial-size circuit
can be built from the preceding description since the total number
of steps is fixed. This proves the claimed many-one reduction.
\end{proof}

\subsection{From containment to one connected target}

\begin{proposition}\label{do:embed}
Let $A$ have one periodic state $o$ and height $h=d+1$, $d\ge1$.
Then $\mathrm{Dom}_d$ reduces to division by $A$ on a connected target
of height exactly $h+1$ with a single fixed point and $D\,2^k$ states
for some $k$. A forward jump circuit can be supplied.
\end{proposition}

\begin{proof}
We explain the role of each branch before giving the address layout.
Write tree products by juxtaposition in this proof. Choose a nonfixed
predecessor $a$ of $o$ on a longest path leading to $o$. Define
\[
             P=U_A^d(o),\qquad T=U_A^d(a).
\]
Both have height $d$.

\smallskip
\noindent\textit{Separating the two kinds of branches.}
Use equal index ranges of size $n\ge1$ for both input lists. Tag
all genuine entries with tag zero and replace absent entries by a
common dummy with tag one, using the positive-depth encoding above.
Add $n$ extra dummy supplies, so the dummy never causes failure.
All list slots now exist. With $U$ a common upper bound on the root
degrees, add $L=DU+1$ fresh paths of length $d$ at each label root,
disjoint except at the root. Denote the resulting labels by $R_i$.
Identical additions preserve and reflect equality, and each label
has a known deepest path.

The extra paths ensure that for any two labels,
\begin{equation}\label{do:sep}
              P\not\cong T\quad\Longrightarrow\quad
                      PR_i\not\cong TR_j.
\end{equation}
Indeed, in $PR_i$ the paths give $L$ copies of the whole child
forest of $P$, since each path below its first edge is a unit up to
depth $d-1$. There are at most $DU<L$ other children in total.
Taking the integer part of each multiplicity divided by $L$ recovers
the child forest of $P$. The same recovery gives $T$ on the other
side. This step matters even if $P,T$ have equal root degree.

\smallskip
\noindent\textit{Turning demands into extensions.}
Make a provisional quotient $X_0$ with one fixed point $y$ and
the following children off the loop, besides ordinary leaves for
unused addresses and padding.
\begin{center}
\begin{tabular}{lll}
\toprule
Source & One child tree per occurrence & Role\\
\midrule
Supply $i$ & $TR_i$ & available position\\
Demand $j$ & $PR_j$ & spare position\\
\bottomrule
\end{tabular}
\end{center}
Consider $B_0=AX_0$. For a demand $j$ denote its spare child by $c_j$.
Mark the child $(a,c_j)$ of $(o,y)$. If $P\cong T$, mark $(o,c_j)$
as well. The marked subtrees are disjoint, of height $d$, and
all those for $j$ have type $PTR_j$. In the second case the extra
mark ensures that the spare itself gives no net gain in capacity.

Here is how to extend a marked subtree. Imagine a model quotient
child of type $TR_j$ and take a terminal $w$ at depth $d$ below it,
using a fixed deepest path in $T$ and the first added path in $R_j$.
Adding one leaf with parent $w$ in the quotient would add $D$ leaves
in the product, with parents $(A(u),w)$ for $u\in A$. All these parents
are in the position with first coordinate $o$ over the model child,
since $A^{d+1}(u)=o$. Transport these attachments to the mark by
exchanging the first two factors in $PTR_j$. For the extra mark use
a fixed isomorphism between $P$ and $T$ instead. The first map is
$P\odot(T\odot R_j)\to T\odot(P\odot R_j)$ by exchange.
For the extra mark use
$\mathrm{id}_P\odot(\phi\odot\mathrm{id}_{R_j})$ for a fixed
$\phi:T\to P$. Call the result $B$.
All the new leaves are at distance $h+1$ from the fixed point.

If containment holds, a distinct supply of the matching type can be
chosen for each demand. If $P\cong T$, also use each demand's own spare
as an additional matching child. Each mark thus has a distinct
destination of the same original type at a product child with first
coordinate $o$. These matches extend to a permutation of the original
child forest within types. At each destination use an isomorphism
from the model quotient child to the chosen quotient child, lifted by
the identity on $P$. The extensions then result from one actual new
quotient leaf per mark. This proves divisibility.

Conversely, suppose $B\cong AX$. The quotient has a single periodic
state, a fixed point. The depth-$h$ walk tree at the product fixed
point did not change. By Lemma~\ref{pre:cancel} the depth-$h$ tree
at the quotient fixed point is exactly that of $X_0$. Removing one
copy of its own depth-$d$ truncation removes the loop child. Thus the
multiset of off-loop child trees through depth $d$ is forced.

Every mark now reaches height $h$. In a product its first coordinate
must therefore be $o$, since $\operatorname{im}A^h=\{o\}$. Cancelling
$P$ in its depth-$d$ truncation forces a child of quotient type
$TR_j$ through depth $d$. Different marks use distinct children.
Leaves cannot contribute because $d\ge1$. For a label of supply
frequency $s$ and demand frequency $m$, cancellation of $T$ and
\eqref{do:sep} give the following bounds.
\[
 \begin{array}{c|cc}
     &\text{required}&\text{available}\\\hline
   P\not\cong T&m&s\\
   P\cong T&2m&s+m
 \end{array}
\]
Either way $s\ge m$.

\smallskip
\noindent\textit{A dense layout without counting valid prefixes.}
For each list entry and each level $0\le j\le d$ allocate a rectangle
of quotient slots. One coordinate is a level-$j$ node of the appropriate
fixed tree $P$ or $T$. The other is any length-$j$ sequence of child
addresses of the label in a common fixed-width format. At level zero
there is one slot. The additional paths use disjoint first addresses
and a canonical continuation. Thus validity is decided by prefix tests.
A valid slot goes to its two parents, or to $y$ at level zero.
An invalid slot goes directly to $y$. No valid slot points to an
invalid one, so these unused slots really are separate leaves.
This works for stars too, even if an unknown number of their child
addresses are valid.

Let $N$ count all allocated quotient slots including $y$, and let $q$
be the known number of marks. Add $2^k-N-q$ further leaves at $y$,
where $2^k$ is the least power of two at least $N+q$. This completes
$X_0$. Use $D$ times these slots for the original product and $Dq$
more states for the extensions. Every offset is computed from slot
widths, fixed level sizes and list lengths. The parent of an extension
is addressed by the fixed factor exchange just described, keeping the
label path unchanged. Comparisons, multiplication and division of
polynomial-bit integers and a fixed number of prefix tests suffice.
In particular the circuit generator never needs a count of valid
indices. The target has $D\,2^k$ states. All states reach the fixed
point within $h+1$ steps, and the padded demand list is nonempty.
Compose the successor up to $h+1$ times and clamp the requested
jump length at that value.
\end{proof}

\section{The higher bits of the count}\label{sec:bits}

Existence and the low bit have the same hardness in our constructions
because hard instances have at most one quotient. For the other bits
we must build genuine ambiguity. It is the presence of a fixed point
that matters here.

The following projection rule is a specialization of the
cancellation theorem of Lov\'asz, as stated in
\cite[Theorem~2]{Ham}. Indeed, each cycle maps to $A$, and $A$
maps to the disjoint union of its cycles by sending a state at
distance $k$ to the phase $k$ steps before its entry phase.
We include a direct proof.

\begin{lemma}\label{bi:project}
Let $I$ be the set of periods of $A$. For any two maps $X,Y$,
\[
 A\times X\cong A\times Y
 \quad\Longleftrightarrow\quad
 C_i\times X\cong C_i\times Y\quad\text{for all }i\in I.
\]
\end{lemma}
\begin{proof}
A connected test map of period $t$ admits a homomorphism to $A$
exactly if some $i\in I$ divides $t$. This set of tests is the union
of those admitting homomorphisms to the $C_i$. In either equality,
multiplicativity lets us cancel each positive test count, while both
product counts vanish at every zero test. Apply Lemma~\ref{pre:cancel}.
\end{proof}

If $1\in I$, taking $i=1$ proves uniqueness whenever division is
possible, in agreement with \cite[Theorem~2]{PZ} and
\cite[Theorem~34]{NG}. Until the subsection on supplied quotients,
assume $1\notin I$.
Put $L=\operatorname{lcm} I$. For a component of period $t$ define
$u(t)=t/\gcd(t,L)$. Every component obtained by multiplying it by
$A$ has the same value of $u$, as in Section~\ref{sec:space}.
Consequently disjoint target parts on disjoint sets of $u$-values
have independent preimages. Every quotient splits uniquely into
the corresponding parts, up to isomorphism. The counts multiply.

Naquin and Gadouleau \cite[Lemma~33]{NG} construct a collision
in the absence of a fixed point. We need to control the entire
fibre, including any solutions other than the two constructed ones.

\begin{lemma}\label{bi:two}
There is a fixed permutation $Z$ whose periods divide $L$ such that
$A\times Z$ has exactly two quotient classes by $A$.
\end{lemma}
\begin{proof}
By Lemma~\ref{bi:project}, any other quotient $Y$ must be a
permutation, since $C_i\times Y$ is a permutation. If $g=\gcd I>1$,
take its smallest prime divisor $p$ and $Z=C_p$. All projections are
$p C_i$. Each period of $Y$ must divide every $i$, and $|Y|=p$.
The only choices are $C_p$ and $p C_1$, both valid.

Suppose $g=1$. Choose an inclusion-minimal set $S$ of primes meeting
every period, and put $R=\prod_{p\in S}p$. In the formal difference
\[
             Z_+-Z_-=\prod_{p\in S}(C_p-p C_1)
\]
take the positive and negative parts with disjoint supports. Both
have the same positive size. Every $C_i$ kills one factor. Thus both
parts are quotients for $Z=Z_+$. For any other quotient $Y$, each
period divides $\operatorname{lcm}(i,R)$ for every $i$ and hence
divides $R$, using $g=1$ prime by prime.

For $d\mid R$ write $z_d$ for the coefficient of $C_d$ in
$Y-Z_-$. For each $p\in S$ some $i\in I$ has $\gcd(i,R)=p$ by
minimality. For $d\mid R/p$, the length $id$ coefficient after
multiplication by $C_i$ gives $z_d+pz_{pd}=0$. Indeed the factors
outside $p$ in a contributing divisor of $R$ must be exactly $d$.
These equations determine all coefficients from $z_R$. The displayed
product has leading coefficient one at $R$, so
$Y=Z_-+z_R(Z_+-Z_-)$. Nonnegativity on the two disjoint supports
forces $z_R\in\{0,1\}$.
\end{proof}

\begin{theorem}\label{bi:shift}
If $A$ has no fixed point, a target of size $D N$ and a binary
integer $j\ge0$ can be transformed in polynomial time into a target
$B'$ of size $D N'$ with $N'$ a power of two, such that
\[
                        c_A(B')=2^j c_A(B).
\]
Here $N'=O_A(N(j+1)^2)$. In particular the transformation respects
full cubes when $D$ is a power of two.
\end{theorem}
\begin{proof}
For $q$ coprime to $L$, multiply each period of $Z$ by $q$,
preserving multiplicities, to obtain $Z(q)$. The product
$A\times Z(q)$ has only label $u=q$. Every quotient is a permutation
by Lemma~\ref{bi:project}, and its periods have the form $qd$ with
$d\mid L$. Dividing them by $q$ commutes with each cycle projection,
since the gcd with $i$ is unchanged and the lcm is divided by $q$.
There are therefore exactly two classes. In contrast, the product
$A\times C_q$ has just one quotient, since every component in it
must come from periods of label $q$ and the quotient has size $q$.

Take the first $j+L$ integers $q_1<\cdots<q_{j+L}$ above $D N$
congruent to one modulo $L$. Append the disjoint products
$A\times Z(q_i)$ for $i\le j$. Their new labels are distinct and
outside the original range. Put $m=|Z|$ and let $N'$ be the least
power of two strictly exceeding
\[
             N + m \sum_{i=1}^{j} q_i +
                    \sum_{i=j+1}^{j+L} q_i .
\]
Let $W=N'-N-m\sum_{i=1}^j q_i$ and take $1\le a\le L$
congruent to $W$ modulo $L$. Use $a$ single cycles at the next $a$
labels and increase the last length by $W-\sum_{i=j+1}^{j+a}q_i$.
The increment is a positive multiple of $L$, preserving distinctness
and coprimality. Appending their products with $A$ fills the remaining
space without changing the count.

The labels form an arithmetic progression before the last adjustment.
The bound on $N'$ follows by summing it. Prefix sums are evaluated by
a quadratic formula, so binary search locates a specified state in
a block with polynomially many bit operations. Within a block only
a fixed number of cycle types and a fixed first coordinate are involved.
The successor uses a table lookup and modular increment. Thus even
exponentially many blocks are handled by a polynomial-size circuit.
\end{proof}

Apply the theorem to the zero-or-one instances of
Theorem~\ref{ha:hard}. Their jump circuits can be built with the new
exponent width, and jumps in the added parts use modular addition
and the fixed powers of $A$. This proves hardness of each fixed
positive bit even with forward jumps. The shift does not preserve the
promise of at most one quotient. For arbitrary binary indices the
upper bound is Theorem~\ref{sp:upper}, and index zero already supplies
hardness when $r\ge2$.

\subsection{When a quotient is supplied}

The count remains hard when existence is guaranteed in the strongest
possible way. The target may be the literal product of two input maps.

\begin{theorem}\label{bi:given}
Fix a map $A$. Given a circuit for $X$, put $B=A\times X$.
If $A$ has a fixed point, $c_A(B)=1$. Otherwise uniqueness, parity
and every fixed bit of $c_A(B)$ are PSPACE-complete. For each fixed
positive $j$ the hard family can be taken to have counts only
$1$ and $2^j$. The periodic permutations of both $X$ and $B$ can be
fixed in advance for that family. The construction supplies jumps,
and $|X|$ is a power of two.
\end{theorem}

\begin{proof}
The first assertion is Lemma~\ref{bi:project}. The upper bound
follows from Theorem~\ref{sp:upper} by building the product circuit.
Assume $1\notin I$. Take the two distinct permutation quotients
$Z_-,Z_+$ of Lemma~\ref{bi:two}, using $Z_-=p C_1$, $Z_+=C_p$
in the common-prime case. They have disjoint cycle-length supports,
and $Z_-$ has at least two cycle occurrences. Indeed, in the
prime-set construction each $R/p$ occurs $p$ times in $Z_-$.

Split the cycles of $Z_-$ into two nonempty lists. Each list alone
is the unique quotient for its own product by $A$. Replacing it by
another quotient and keeping its complement would give a different
quotient for the full product that still shares a length with $Z_-$.
This excludes $Z_+$, the only other possibility. The same argument
works after scaling lengths by $q$ coprime to $L$.

Fix $j\ge1$. Use $j$ scaled copies of $Z_-$ with distinct labels
$q_i=1+iL$ for $1\le i\le j$. Pad their total size to a power of
two with single cycles by the padding rule of
Theorem~\ref{bi:shift}, using $q_{j+1},\ldots,q_{j+L}$ from this
same sequence as fresh labels. All cycle lengths and multiplicities are constants
here.

At every cycle vertex put a copy of one of two rooted trees $S',T'$
of the same power-of-two size, identifying its root with the vertex.
Use $S'$ on the first list of each copy and on the padding cycles,
and $T'$ on the second list of each copy. Construct $S',T'$ from
Lemma~\ref{ha:source} by putting $S,T$ respectively below a new
root as its unique nonleaf child subtree and using unused path
addresses as leaves at the new root. Thus $S'\cong T'$ precisely
when the sentence is true. This defines the input $X$. Its successor
and jump circuits are polynomial in size since paths have polynomial
length and the eventual cycles have constant period.

To compute the fibre, compare products by each $C_i$ instead of
the product by $A$, using Lemma~\ref{bi:project}. Multiplying a
component by $C_i$ repeats the cyclic sequence of its attached
rooted trees, with no change to any tree. If every output sequence
is constant, each input sequence must therefore be constant too.
Components can be separated by their common rooted tree as well as by
their label $u$. For each pair of labels the equations on cycle lengths
are exactly the permutation projection equations, since the trees
are prescribed. Conversely every solution of those equations lifts
uniquely by attaching the prescribed tree at every cycle vertex.

When $S'\cong T'$, each scaled copy consequently gives two choices.
When they differ, the two lists separate and both are forced.
Each padding cycle is forced in either case. The counts are $2^j$
and $1$, respectively. This proves hardness for bit $j$. For
uniqueness and parity use $j=1$ and the complement of the truth
problem, which is also PSPACE-complete.
\end{proof}

\section{An exact characterization of the whole number}\label{sec:whole}

A bit classification does not say which functions can be encoded in
one count, with no decoding. We now show that the product form in
the space upper bound captures exactly that information.

\begin{theorem}\label{whole}
Fix any $A$ without a fixed point. The functions that can be written
as $x\mapsto c_A(B_x)$ for a polynomial-time construction of a
successor circuit are exactly the functions
\begin{equation}\label{wh:prod}
           x\longmapsto
           \prod_{0\le i<2^{m(|x|)}} f(x,i),
\end{equation}
where $m$ is a nonnegative integer polynomial and $f$ is a
nonnegative integer function computable in deterministic polynomial
space with polynomially many output bits. The characterization holds
with forward jumps required, and for full cubes if $D$ is a power
of two. For everywhere positive functions the representation can
even supply $X_x$ and set $B_x=A\times X_x$.
\end{theorem}

In particular every polynomial-space function with polynomially
many output bits representing a nonnegative integer reduces to
the count by \emph{exact equality}. Conversely, under any fixed
polynomial promise on the bit length of the count, the answer can
be written in polynomial space by Theorem~\ref{sp:upper}.

\begin{proof}
For the upper direction use the product at the end of
Section~\ref{sec:space}. The input length of the constructed instance
is polynomial in $|x|$. Order the blocks by scans as in the algorithm,
and on index $i$ compute the corresponding block count, returning
one for unused slots. On failure of a preliminary test return zero
for index zero and one elsewhere. A fixed polynomial $m$ suffices
for all indices. Every factor has polynomial bit length.

For the converse, bound $f(x,i)$ by $K=2^b$ for a polynomially
bounded, efficiently computable $b\ge1$. For every $i$ and every
$2\le k\le K$ we will construct a group of components with exactly
\[
           \begin{cases}
           k &\text{if }f(x,i)=k,\\
           1 &\text{otherwise}
           \end{cases}
\]
quotients, always using a known product. For fixed $i$ this gives
$\max(1,f(x,i))$ when multiplied over $k$. We use one separate
test to handle all zeros.

\paragraph{Turning a comparison into two colours.}
The predicate $f(x,i)=k$ has a polynomial-space decider on fixed-width
fields. Use Lemma~\ref{ha:source} with the quantified computation
of Section~\ref{sec:hard}. Use $m$ bits for $i$ and $b+1$ for
$k$, including the value $2^b$. At each input length the quantifier
prefix and tree height can be fixed independently of the values
of $i,k$. Only the initial configuration in the matrix needs these
bits. Thus a single polynomial-size path predicate takes $i,k$ as
additional arguments.

We use two colours given by these trees, and an independent marker
bit. Make a new root, attach the chosen tree below it, and attach
one further nonleaf child carrying a path longer than the common
tree height, with two distinct lengths for the two marker values.
Unused addresses become leaves at the new root. More precisely
reserve one block of $2^{m_0+1}$ path addresses for height $m_0$
as in Theorem~\ref{ha:hard}, a root slot and $m_0+3$ path slots
for marker lengths $m_0+1,m_0+2$ below the child. Round up to one
common power-of-two size $C$. The two nonleaf children are distinguished
by height. Marker values are always distinct, and for either marker
the colours coincide exactly on equality. In that case the number
of unused addresses also agrees.

\paragraph{The local count.}
Let $t=k-1$, let $q>1$ be coprime to $L$, and put $g=\gcd I$ as
in Section~\ref{sec:bits}. Use label $u=q$. Attach the rooted trees
just described to cycle vertices of a map $X_{i,k}$, identifying
their roots with the vertices. We seek the number of preimages of
$A\times X_{i,k}$. By Lemma~\ref{bi:project} we may use the equations
for every $C_a$ with $a\in I$. Such a projection preserves the
shortest repeating cyclic word of attached rooted trees, up to
rotation, since it simply repeats the sequence around each resulting
cycle. Every quotient component must therefore use one of the
displayed shortest words. For a fixed shortest word the only choices
are the multiplicities at lengths divisible by the word length.

If $g=1$, take $t$ copies of the positive part $Z_+$ of
Lemma~\ref{bi:two} with all lengths multiplied by $q$. There are at
least two different positive lengths since the hitting set contains
at least two primes. Give all longest cycles the first colour and
the others the second, constant on each cycle, with marker zero.
When the two colours coincide, after dividing lengths by $q$ we
obtain exactly the permutation equations for $t Z_+$. Indeed every
length must divide every $\operatorname{lcm}(a,qR)$ and have label
$q$. The gcd of those upper lengths is
$\operatorname{lcm}(\gcd I,qR)=qR$, as one sees prime by prime.
Since $u(t)=q$ implies $q\mid t$, all possible lengths are $qd$
with $d\mid R$. The kernel computation in
Lemma~\ref{bi:two} shows that all solutions are
\[
             (t-j)Z_+ + j Z_-,\qquad 0\le j\le t
\]
with integral $j$. When colours differ, the two sets of lengths
are separate. Each sublist is forced. A replacement keeping the
other sublist would retain at least the full multiplicity of one
positive length, which forces $j=0$ after forgetting colours.
Thus the respective counts are $k$ and one.

If $g>1$, choose a prime $p\mid g$, put $e=g/p$, and take $t$
cycles of length $qg$. Mark exactly the positions divisible by $e$,
numbering from zero. Give the positions divisible by $g$ the first
colour and all other positions the second. The shortest word has
length $e$ when the colours agree and $g$ otherwise. This includes
$e=1$, where every position is marked. All preimage lengths divide
$\gcd_{a\in I}\operatorname{lcm}(a,qg)=qg$, and have label $q$.
With distinct colours only $qg$ is possible. With equal colours
the options are $qe,qg$. If their multiplicities are $v,w$, every
projection imposes exactly
\[
                          v+p w=p t .
\]
Indeed each projected length is $qa$ with multiplicities $e,g$
per input cycle respectively. There are exactly $t+1=k$ solutions.
In either case periodic order and the shortest word give a single
isomorphism type at each permitted length, with no choice of a
starting position.

\paragraph{Zero, independence and address costs.}
Use lexicographic order and give $(i,k)$ label
$q=1+L(1+i(K-1)+k-2)$. These labels are distinct and larger than
one. To produce zero exactly where required, use
Theorem~\ref{ha:hard} once for the polynomial-space predicate
$\forall i\ f(x,i)>0$. Its target has only label one and size
$D N_0$ with $N_0$ a power of two. Omit this target and set $N_0=0$
when the function is everywhere positive. The counts multiply by
independence of labels.

The size of $X_{i,k}$ is $C c q(k-1)$, with $c=|Z_+|$ or $g$
respectively. The sum of these sizes over an initial segment of the
list can be computed without traversing it. On a complete row the
summand is linear in $i$ and quadratic in $k$. Sum the first two
powers of $k$ over the row and then the resulting linear function
of $i$ over all complete rows. Add a partial row in the same way.
All sizes have polynomial bit length. Let $S_0$ be $N_0$ plus this total. Use the least power of two
strictly above $S_0$ plus the sum of the next $L$ fresh labels.
Use those labels for the single-cycle padding from
Theorem~\ref{bi:shift}. Multiply
the padding cycles by $A$ as well.

Binary search on prefix sizes locates the group. Inside a group
division with remainder recovers a copy number, cycle type and
position, and an address in its rooted tree. All tree tests take
polynomial time. Jumps climb at most polynomially many levels before
using modular addition. In the zero test, larger jump exponents
also cause no difficulty since the transient height there is
polynomial and all periods divide $L$. These algorithms unroll
to polynomial-size circuits constructible in polynomial time.
For the positive case we can arrange the addresses as a literal
product with $A$ by using one common first coordinate.
This proves~\eqref{wh:prod} with exact equality.
\end{proof}

There is an equivalent description that does not mention a product
representation.

\begin{proof}[Proof of Theorem~\ref{wh:prime}]
Necessity follows from the block product and Theorem~\ref{sp:upper}.
For sufficiency let $M=2^p$, increasing $p$ if needed. Index
factors by pairs $(a,j)$ with $1\le a\le M$, $1\le j\le M$.
Use $p$ bits each for $a-1,j-1$.
For $F=0$, detected by a scan of all its bits, use factor zero at
$(1,1)$ and one elsewhere.
Otherwise return $a$ if $a$ is prime and $a^j$ divides $F$, and
one in every other case. Trial division of $a$ uses polynomial
space. Provided we can test divisibility, the product is $F$ by
unique factorization.

Here are details on computing with an exponentially long divisor
$y=a^j$. A balanced product tree as in Section~\ref{sec:space}
gives its bits, and a scan gives its length $b\le M(p+1)$.
Set $T=M+2$ and $z=1-y/2^b$, so $0\le z\le1/2$. Then
\[
  \left\lfloor F/y\right\rfloor =
  \left\lfloor \frac{F}{2^b}\sum_{s=0}^{T-1}z^s+2^{-b}\right\rfloor .
\]
Indeed the omitted tail is $Fz^T/y<1/(4y)\le 2^{-b}$,
while $2^{-b}<1/y$. Rounding down after adding the correction is
therefore exact even at multiples of $y$.

With denominator $2^{bT}$ the numerator is
\[
  2^{b(T-1)}+\sum_{s=0}^{T-1} F(2^b-y)^s 2^{b(T-1-s)} .
\]
This is a sum of $T+1$ integers of $O(bT+M)$ bits. Each summand uses shifts, subtraction and a
balanced product of at most $T+1$ factors, with access to the
original bits of $F$. Subtraction needs just a borrow in a scan.
Sums use a column carry of $O(\log(T+1))$ bits. Product trees have
polynomial depth and their positions and carries have polynomial
bit lengths. Hence the floor is available bit by bit by dropping
$bT$ low bits. Multiply by $y$ and compare with $F$ by another
scan. This is a fixed number of nested polynomial-space computations,
so each factor in the proposed representation satisfies
Theorem~\ref{whole}.
\end{proof}

\section{Division with local updates}\label{sec:locality}

We prove the decision part of Theorem~\ref{main:local} first.
With $b$ state bits we give each output by a list of input positions
and a truth table. A fixed bound depending on $A$ thus uses
$O_A(b\log(b+2))$ bits for the whole successor description.
For $D2^k$ states the high field is a number in $[0,D)$ and the
low $k$ bits are unrestricted. Each constructed output is in range
on every legal input, without using the decoding convention to
perform a global range check. When $D$ is a power of two this
accounts for the entire cube.

A change to one output coordinate may change exponentially many
successor entries. Indeed, for two $d$-local maps on a cube,
fixing at most $2d$ input bits can force any observed coordinate
disagreement. The constant number of changed entries in
Theorem~\ref{ha:hard} is a separate guarantee.

A natural way to give a local encoding of a circuit computation is to
write one bit per gate and check each equation separately. But if
any check fails, how can the next state know to reject the whole
address? We arrange for the erroneous addresses to have their own
descendants, outside the branches used in the test.

\subsection{An array of rooted trees}

\begin{lemma}\label{loc:array}
Consider a list of unordered trees of positive depth bound $d$,
indexed by binary words $z$ of a common width. A circuit on $z$ and
a path recognizes the valid paths in the indicated tree, with a
fixed common bit width for each child address. Assume $d$ is
polynomially bounded. There is a local implementation of a forest
with one distinguished root for each $z$, having exactly the indicated
trees at these roots. All other roots have depth at most $d$ as well.
The address width and construction time are polynomial in the
description and $d$. The locality bound is absolute.
\end{lemma}

\begin{proof}
Use two modes, root and ordinary, each with a field for $z$ and a
payload. A distinguished root has zero payload. We specify the
parent of every ordinary state. The successors of the root states
will be assigned later.

An ordinary payload contains a unary depth word $a_1\ldots a_d$,
$d$ path words and $d$ blocks of gate values. Block $i$ describes
the validity circuit on $z$ and the first $i$ path words, with length
$i$ fixed. Use fan-in two and test the following conditions separately.
\begin{itemize}
\item $a_1=1$ and $a_i\ge a_{i+1}$, one test for each inequality.
\item If $a_i=0$, all bits of word and block $i$ are zero, tested
one bit at a time.
\item If $a_i=1$, all gate equations in block $i$ hold and its
output is one, with a separate test for each requirement.
\end{itemize}
Give each test an error bit, never read by the tests. Update that bit
by OR with the failure of its own test. Such an update reads at most
five bits. Preserve $z$ and put $a_{d+1}=0$. If $a_2=1$, stay in
ordinary mode and shift the depth word to the left with zero fill.
AND each bit of word and block $i$ with the old $a_{i+1}$. If
$a_2=0$, go to the root mode, clearing everything in the payload
except the updated errors.

Even an arbitrary initial address leaves ordinary mode in at most
$d$ steps. Call an ordinary state correct if the tests pass and all
errors vanish. Each valid nonempty path has exactly one correct
encoding, by unique evaluation and validity of all prefixes. A
correct state goes to the correct prefix or the distinguished root.
Conversely an ordinary predecessor of either must pass all tests
and have no old errors. In particular a failure in the very last
step prevents entry into a distinguished root. This proves the
claim on all addresses.
\end{proof}

All subsequent implementations use a constant number of modes,
possibly together with a selector of constant width. An output
depending on a bounded number of inputs in each mode still depends
on a bounded number in total. Common payload widths can be arranged
exactly. In Lemma~\ref{loc:array} an additional unused constant
gate costs three bits, for its value, its inactive zero test and
its active gate test. Add as many as fit. Clear the remaining zero,
one or two spare bits on each ordinary step, OR-ing their old
values into one chosen error bit in addition to its usual update.
The test for these bits is unconditional, even at exit.

We will use forward jumps as well. After $s$ surviving ordinary
steps, the depth word has shifted by $s$. Each path or gate bit
at $i$ is its initial value AND the initial
$a_{i+1},\ldots,a_{i+s}$, with zero padding. The first zero starting
at position two determines the exit. Each error is the OR of its
initial value and the failures of its individual test at the
earlier steps, including the exit step when applicable.
These expressions use constant depth with unbounded AND and OR,
and polynomial size, even if $d$ varies. Comparisons with each
of polynomially many early times can be performed in parallel.

\subsection{Two or more periodic states}

Use the trees $S,T$ of Lemma~\ref{ha:source}. Construct $X_0$ of
Theorem~\ref{ha:hard} as follows. Put $S,T$ at the two distinguished
roots in Lemma~\ref{loc:array}, using one index bit. Send every
root of the array to $w$, and $w$ to the loop $y$. Denote the two
distinguished roots by $c,e$. Reserve a full marker mode of $M$
addresses, all leaf children of $c$. The special states $y,w$
are zero-payload states of separate modes. All unused states of
these modes and of any surplus modes point to $y$.
This fills a cube. The array level drops at every correct step
so the maximum transient height is $K=m+2$, with $m$ the height
of $S,T$. Here $c,e$ themselves are the roots of $S,T$.

In the product $A\times X_0$ make the same switch as before, now
moving the entire group of $gM$ leaves from $(a_*,c)$ to $(a_*,e)$,
where $g=|A^{-1}(a_*)|$. Only the index output bit changes.
All iterates of order at least two still agree. At
$\omega=(A(a_*),w)$, remove the common children, including every
contribution of an erroneous address. With $Q=U_A^m(a_*)$ and
$H$ denoting addition of $M$ leaves at the root, the comparison is
\[
  [Q\odot H(S), Q\odot T]\quad\text{against}\quad
  [Q\odot S,Q\odot H(T)].
\]
Full-height cancellation reduces it to the same comparison without
$Q$. It holds exactly if $S\cong T$: if they differ, the occurrence
of $T$ on the left cannot match $H(T)$ since the degree increases.
The comparison through one level less always succeeds. Since $K-1>D$,
the unchanged-root proof in Theorem~\ref{ha:hard} now applies with
$K$ in place of its depth parameter. It again gives count zero or one.
The noncanonical children of $w$ have height at most $m$, so the
height bound on the whole map also holds. In fact every component
reaches height $K$, since one may pair a deepest ordinary address
with a periodic phase reaching the desired cycle. We may increase
$K$ in advance by adding unary levels to the common tree construction.

Polynomial-space isomorphism testing for circuit maps is already
used by Aracena et al.\ \cite[proof of Theorem~7]{ABG}. They ask
whether a map has \emph{some} realization of bounded interaction
in-degree. Here both input maps already have such realizations,
and the issue is whether they are isomorphic to one another.

\begin{corollary}\label{loc:rooted}
On a common Boolean cube, consider two local maps with the zero word
as a loop reached from every state within $s$ steps. For each fixed
$s\ge2$ their isomorphism problem is many-one equivalent to $E_s$,
even if only one coordinate function differs and the iterates from
time two agree. With $s$ in unary the problem is PSPACE-complete.
The lower bounds permit eight inputs per coordinate and supply
forward jumps.
\end{corollary}
\begin{proof}
For the upper direction a valid path lists nonzero states whose
successors are the named parents. At polynomial depth one can also
compare child multiplicities recursively by scanning possible children
and using polynomial space.

For the converse take the two lists of potential root children
of the given trees. Use the same length for both, tagging true
entries with zero and replacing missing ones by a common label
tagged one as in Proposition~\ref{do:embed}. This requires
$s-1\ge1$. Make one array of depth $s-1$ with both lists, the
index consisting of a side and a slot number. Every root goes
to the zero loop. Send a marker mode of leaves to the distinguished
roots in the first list, preserving the slot number. In the other
system point them to the second list instead. All remaining modes
go to zero. Three mode bits and at most five further bits per
output suffice, taking the exact payload width of the array.

Write $X,Y$ for the two label multisets. Cancelling common children
of the loop gives the test $H(X)+Y=X+H(Y)$, with $H$ adding the
same positive number of marker leaves to each root. If $X-Y$ is
nonzero, an entry of minimum root degree in its support has zero
coefficient in $H(X-Y)$, a contradiction. This proves equivalence.
For unary $s$ apply Lemma~\ref{ha:source}.
\end{proof}

The full-cube encoding in Section~\ref{sec:earlier} transfers the
hardness result of Lohrey and Mathissen \cite[Theorem~3.12]{LM}.
Together with the polynomial-space isomorphism test cited above,
it gives the following corollary. The proof below derives the
hardness from the fixed-divisor reduction.

\begin{explicitcorollary}\label{cor:circuit-iso}
Isomorphism of finite maps given by successor circuits is
PSPACE-complete under deterministic polynomial-time many-one
reductions. Hardness holds on full Boolean cubes.
\end{explicitcorollary}

\begin{proof}
For membership, reject unequal state counts. In each map, scan
the least periodic state of each connected component as its
representative, as in Lemma~\ref{sp:iso}. For each representative
in either map, rescan both lists and count the components isomorphic
to its component, using that lemma for each comparison. The maps
are isomorphic exactly when all these multiplicities agree.
A scan index and a multiplicity count each use at most $b+1$ bits,
where $b$ is the larger address width. The comparisons run
sequentially and reuse polynomial space, even with exponentially
many components.

For hardness, take $A=2C_1$ in the reduction of
Theorem~\ref{ha:hard} and output the maps $B$ and $B_0$ it
constructs on a common full cube. The proof gives $B\cong B_0$
when the quantified sentence is true. Otherwise $B$ has no
quotient by $A$, whereas $B_0=A\times X_0$ does. Thus the
two maps are isomorphic exactly when the sentence is true.
\end{proof}

\subsection{One periodic state at height one}

Use the predicate and widths of \eqref{lo:majority}. Give the target
addresses $(j,t,z,u,E)$, where $0\le j<D$, $t$ is a three-bit mode
and $E$ has room for a witness and a transcript of the circuit for
$R$. It also has room for a list of the failures of all gate equations
and the output-one requirement. Use the larger width. Interpret $E$
as witness and transcript, ignoring spare inputs, and denote the
list of failures padded with zeros by $e(z,u,E)$. Each bit is local.
For given $z,u$ some $E$ gives zero exactly when a witness exists.

Use four distinct modes $P,Y,L,F$ besides the loop mode.
Each successor ignores $j$:
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Source mode & Successor\\
\midrule
$P$ & $(0,Y,z,0,E)$\\
$L$ & $(0,P,z,u,e(z,u,E))$\\
$F$ & $(1,P,z,u',0)$, where $u'$ clears the high bit of $u$\\
Others, including $Y$ & The zero word\\
\bottomrule
\end{tabular}
\end{center}
The zero word uses the loop mode. Each fibre size is divisible by
$D$ since whole $j$ groups go to the same destination. At the loop
at most one member of each incoming group lies in the image.
The $P$ states receive only leaves.
At $(0,Y,z,0,E)$ there are $DU$ predecessors. For $E\ne0$
at most the $U$ with $j=0$ are in the image. For $E=0$ the two
possible values of $j$ give exactly
\[
           \#\{u:\exists v\ R(x,z,u,v)\}+U/2
\]
image predecessors. Thus \eqref{lo:fibres} holds exactly for the
desired instances. The target has height three.

\subsection{One periodic state at height at least two}

Follow Proposition~\ref{do:embed}, with $d=h-1$ and the same
$P,T,a$. We give the layout in some detail because an accidental
supply created by an erroneous address would invalidate the reduction.
Use two supply blocks and one demand block with a common binary
index $z$: the second supply block consists of dummies. Write $V_z$
for the corresponding tagged label, suppressing the block.
Set $F=T$ for supply and $F=P$ for demand.

In the provisional quotient allocate one root mode per block, with
fields $z$ and a payload of $p$ bits. All root states go to the
loop. We call the root child with zero payload canonical at its index.
Use the array construction for $V_z$, allocating a separate ordinary
mode for each level $i$ and each level-$i$ vertex of $F$. These are
constant choices. The fixed level determines active fields, so no
depth bits are needed. Check and update errors as before, clearing
fields above level $i-1$, following the indicated parent in $F$
and retaining $z$. Level one goes to the root mode. Under each
canonical child this gives exactly $F\odot V_z$.

Put $M=2^p$. Choose a constant $C>D^2$ and add $CM$ paths of
length $d$ to each $V_z$, obtaining $R_z$. Implement them by further
modes indexed by a colour among $C$, a positive level $i$ and a
level-$i$ vertex of $F$. Preserve the entire payload on the way
back to level one, following the fixed parent with the same colour.
At level one clear the payload and go to the corresponding root
mode. Thus colour and payload index the $CM$ paths, and they all
reach the canonical child at their own $z$. Its full type is
$F\odot R_z$. A noncanonical root child has degree at most $DM$
since only ordinary level-one states with that index can contribute.
Also the ordinary part at a canonical child has degree at most $DM$.
Consequently division of each multiplicity by $CM$ and rounding
down recovers the child forest of $F$, just as in \eqref{do:sep}.

Reserve a whole extension mode for the first kind of mark and, if
$P\cong T$, one for the second kind. The number of all modes is
constant. First add a separate mode for the loop, then round the
number of modes up to a power of two. All addresses in the loop
and surplus modes point to the loop. Outside the reserved modes the
target is the product of $A$ with this provisional quotient. In each
extension mode direct every address with high coordinate $u$ and
index $z$ to the parent specified in Proposition~\ref{do:embed}
using the first colour and the all-zero path payload. The parent
coordinates are fixed lookups from $u$ and the mode, preserving $z$
and clearing the payload. This supplies $M$ copies of the prescribed
set of $D$ leaves over each mark.

The matching proof in Proposition~\ref{do:embed} now adds $M$ leaves
at each matched quotient position. Conversely each extended mark
still forces a distinct quotient child of type $T\odot R_z$ through
depth $d$. Its degree is at least $CM$, ruling out every noncanonical
child. The same inequalities prove containment. The height is $h+1$.
In both constructions for a single periodic state, jumps may simply
compose constantly many steps and clamp the exponent.

\section{All counts with local updates and bounded periods}
\label{sec:tables}

The proof of Theorem~\ref{whole} used auxiliary coprime periods to
keep different groups of choices apart. Its prefix sums and binary
search also allowed different group sizes. Both devices are difficult
to reconcile with a local update. Instead, we distinguish groups by
their attached trees. We give every group the same number of copies,
arranging that the excess copies are forced.

\begin{theorem}\label{loc:whole}
For each fixed $A$ without a fixed point all products
\eqref{wh:prod} are obtainable exactly by local successors on
$D\cdot 2^n$ states, with a locality bound depending only on $A$.
All periods divide $L=\operatorname{lcm}I$, and their multiplicities
are available in polynomial time. Forward jumps can be supplied.
For an everywhere positive function one may provide a local $X$
on $2^n$ states and set $B=A\times X$ literally.
\end{theorem}

\subsection{Selecting entries by adding leaves}

A table lists rooted trees indexed by binary words. We use two
tables of stars and one table of binary trees. In a star table the
degree $\nu(z)<2^w$ is specified by a comparison circuit testing
$u<\nu(z)$ for a $w$-bit word $u$, where $w\ge1$. The last table
is described as in Lemma~\ref{loc:array}. The three index widths
need not agree. To distinguish the three selections, we add
enough leaves to put the chosen root degrees in disjoint ranges.

\begin{lemma}\label{loc:select}
For these fixed tables one can construct a rooted map $G$ on a
bit cube whose isomorphism type encodes the types of three selected
entries, one from each table. Two selections give isomorphic maps
exactly when the corresponding selected types are equal. Selection
is used only to set the destinations of three groups of leaves at
distance two from the loop. Each coordinate needs at most one
selected index bit per table, in addition to a bounded number
of other bits.
\end{lemma}

\begin{proof}
Use a constant-width mode and $p$ further bits, with $p>w+1$.
Allocate a root-slot mode and an ordinary mode to each table.
All root slots go to the zero loop, as do the unused modes,
which include mode zero. A distinguished slot contains its
table index and zeros elsewhere. For the binary table use
Lemma~\ref{loc:array}, making $p$ large enough for every layout.

For a star the ordinary states have fields $z,u$, the gate values
of the comparison circuit, and spare bits. Send each to a root slot
with the same $z$ and the list of failures of the gate equations,
the output-one test and a zero test for each spare bit. Pad with zeros.
The list fits, since dropping $u$ frees at least one bit.
Exactly one leaf per accepting $u$ reaches the distinguished slot,
by unique gate evaluation.

Write $M=2^p$. For table $j=1,2,3$ reserve $j$ marker modes.
All $jM$ states in them are leaves sent to the selected distinguished
slot. Write $H_j$ for addition of $jM$ leaf children. In the multiset
of children at the loop, table $j$ thus replaces the selected type
$V$ by $H_j(V)$. Compare selections by subtracting the common
multiset before any markers are added. This removes even the
possibly large trees at malformed slots. All subtracted types $V$
have degree less than $M$. The only positive term of degree in
$[jM,(j+1)M)$ is $H_j(V)$, from which removing $jM$ leaves
recovers $V$. Conversely equal selections up to type give equal
multisets.
\end{proof}

We may prescribe a different selection at each phase of a fixed
cycle. Advance the phase at \emph{every} step, including steps
outside the cycle. Use the selection for the phase two steps ahead
when directing a marker leaf. Indeed, an address at distance $a$
from the loop in the rooted construction has a unique starting
phase reaching the prescribed vertex, namely $a$ steps before it.
Only marker destinations vary, and all markers have distance two.

\subsection{Which copies can contribute?}

Each copy contains a fixed list of cycles. We call the rooted
tree attached at a cycle vertex its \emph{decoration}. The factor
index $i$ and proposed value $k$ of $f(x,i)$ specify a group of
copies. The address stores $k-1$ so all $b$-bit patterns encode
$1\le k\le 2^b$. The index $t$ selects a copy in the group,
and a copy is active when $t<k-1$. At each cycle phase, $\mu$ and $\sigma$ are
the marker and role bits. The decoration selects one entry from
each of the following tables.

\begin{center}
\small
\begin{tabular}{@{}lp{0.69\linewidth}@{}}
\toprule
Table & What its selected entry controls\\
\midrule
1. Group and marker & Encodes $(i,k,\mu)$, keeping different
groups and different markers apart.\\
2. Active status & Gives the same star for both roles when
$t<k-1$, and stars of different degrees otherwise.\\
3. Value comparison & Gives two role types that coincide
exactly when $f(x,i)=k$.\\
\bottomrule
\end{tabular}
\end{center}

\begin{proof}[Proof of Theorem~\ref{loc:whole}]
Use the widths $m,b$ of Theorem~\ref{whole} and $K=2^b$.
Allocate copies indexed by $(i,k-1,t)$ with respective widths
$m,b,b$, using every bit pattern. In particular $1\le k\le K$.
Call a copy active if $t<k-1$. There are $k-1$ active copies in
each group $(i,k)$. We never evaluate this inequality globally in
the successor.

Each copy carries the same constant collection of cycles, specified
below. Each phase prescribes two bits, a role $\sigma$ and a marker
$\mu$. Choose the following three tables and selections:
\begin{enumerate}
\item The first index is the concatenation of $i,k-1,\mu$.
Its star degree is the index as a binary integer.
\item The second index consists of $k-1,t,\sigma$. The star degree
is zero for $t<k-1$ and $1+\sigma$ otherwise.
\item The last index consists of $i,k-1,\sigma$. Its entry is
side $\sigma$ of the tree pair in Lemma~\ref{ha:source} for the
polynomial-space predicate $f(x,i)=k$. As before the quantifier
prefix is fixed given the field widths and the input length.
\end{enumerate}
Each phase uses the resulting $G$ as its attached tree. Every copy
contains the \emph{entire} three tables. For example, the capacity
test in the second table uses the index written in the ordinary
address itself. Only the marker destinations read the external
copy bits. This ensures that all background branches are identical
even when the comparison circuits have different values on the
selected indices.

The type of the decoration identifies $(i,k)$, the marker $\mu$
and the active or inactive status. Given those data, the roles agree
in type precisely for an active copy with $f(x,i)=k$. Within either
status all copies with the same role and marker agree, independently
of $t$.

\paragraph{Counting.}
By Lemma~\ref{bi:project} and the shortest-word argument of
Theorem~\ref{whole}, choices are independent for distinct shortest
cyclic words of decorations. In particular different groups and
different statuses are independent. Put $g=\gcd I$.

If $g=1$, use the cycles of $Z_+$ from Lemma~\ref{bi:two}. The
marker is always zero. The longest cycles have role zero, the others
role one. Both occur and the two sublists have disjoint length
supports. For $n'>0$ copies of one status, first erase the roles in
the projection equations. The relaxed equations have exactly the
solutions
\[
             (n'-u)Z_++uZ_-,\qquad 0\le u\le n',
\]
by the same kernel computation, without any scaling of lengths.
If roles coincide all choices lift. If they differ, replacing either
sublist while retaining the other leaves at least the original
multiplicity at some length $d$ in the support of $Z_+$. At this
length the relaxed solution has multiplicity $(n'-u)(Z_+)_d$,
forcing $u=0$.
Subtracting the preserved sublist shows the replacement is trivial.

If $g>1$, take a prime $p_0\mid g$, put $e=g/p_0$ and use a single
cycle of length $g$ in every copy. The marker is one exactly at
multiples of $e$ and the role is zero exactly at phase zero.
The shortest word has length $e$ for equal roles, and $g$ for
different roles. Each candidate length divides $g$ by the cycle
projections. Thus different roles force length $g$ and give a unique
choice. For equal roles the multiplicities $v,w$ at lengths $e,g$
satisfy $v+p_0w=p_0 n'$ for $n'$ copies. All $n'+1$ solutions work.

In both cases the inactive copies contribute one, and the active
copies contribute $k$ when $f(x,i)=k$ and one otherwise. Empty groups
contribute one. The total is $\prod_i\max(1,f(x,i))$.

\paragraph{Filling the cube.}
Let $c$ be the constant number of cycle positions per copy. Take a
selector of constant width $b_0$ with $2^{b_0}>c+1$. The first $c$
values run the cycles above, preserving $(i,k-1,t)$, with the
remaining fields for the decoration. In the positive case merge
all remaining selector values into one constant map: every address
there points to one fixed state there. This adds a single component
of height one. Its decoration cannot coincide with the others,
whose markers reach depth two. Its quotient contribution is one
by Lemma~\ref{ha:unique}. This constructs $X$ on a full cube. Take
$B=A\times X$.

For an arbitrary function reserve one more selector value for
a zero test, keeping at least one padding value. Use the literal
product just described on the nonreserved part. On the reserved
part use the construction for two or more periodic states in
Section~\ref{sec:locality} on the polynomial-space predicate
$\forall i\ f(x,i)>0$. Choose its common component height $K_0$
larger than $h$ and the upper bound on the height of the decorations.
First fix these depths, then increase the zero test's address width
by checked dummy gates until it can accommodate all fields of the
other part. Use the exact padding of Lemma~\ref{loc:array} in the
binary table and spare bits in the stars. This changes none of the
depth bounds. Thus both parts use the same number of low bits under
the selector. The high field is always in $[0,D)$.

For any quotient component of height $H>h$, every component produced
by multiplication by $A$ has height exactly $H$. Indeed each orbit
of two cycles projects onto the entire second cycle, so pair a
deepest point with a periodic first coordinate of the right phase
to reach that orbit at step $H$. Shorter components of height at
most $h$ stay within that bound. Hence in every solution the
$K_0$ part splits off intrinsically, and its count multiplies the
remaining count. This gives exactly \eqref{wh:prod}.

\paragraph{Circuit costs.}
Only a constant number of selector and mode bits are used. The
ordinary successor coordinates have an absolute locality bound,
and the selected indices use raw input bits or fixed phase functions.
The first coordinate and every phase transition are fixed lookups.
This gives a bound depending only on $A$, with a linear number of
constant-size local truth tables in the address width. The width
and description construction are polynomial in $|x|$.

There are $2^{m+2b}$ copies of the fixed cycle list and one padding
loop before multiplication by $A$. The optional zero test contributes
one further copy of the periodic part of $A$ to the target.
Thus multiplicities are computable directly in binary. All periods
divide $L$. For jumps use the masked shifts and failure formulas
following Lemma~\ref{loc:array}. The marker phase rule needs only
the initial phase, since the marker is a leaf. In the fixed cycles
and $A$ one uses comparisons with constant early times and reduction
modulo $L$. This yields constant depth with unbounded AND, OR and
fixed modular gates: weight the exponent bits by $2^i\bmod L$ using
at most $L-1$ copies per bit. For power-of-two $L$ only low bits are
needed for the residue. The early-time comparisons still inspect
the full exponent. The jump size is polynomial in the reduction input
length and the binary exponent width.
\end{proof}

Undoing just the zero-test switch gives a literal product on the
same states. Its successor differs in only one output coordinate,
and its iterates from time two agree pointwise with those of the
constructed target. Hence even that extra comparison product can
be supplied in the general case.

\begin{proof}[Proof of Theorem~\ref{main:local}]
Section~\ref{sec:locality} gives the table of Theorem~\ref{main}
with all stated promises. For a fixed positive bit $j$ and no
fixed point, apply Theorem~\ref{loc:whole} to a single factor
taking values one and $2^j$ according to a polynomial-space test.
Index zero suffices when the index is part of the input. All upper
bounds apply without the restrictions.
\end{proof}

\section{The smallest period bound allowing multiple quotients}
\label{sec:cap}

A period bound can force uniqueness even for a divisor with no
fixed point. In fact the first bound permitting any ambiguity
already permits the entire range of counts in Theorem~\ref{whole}.

Let $\mathcal J$ be any set of positive integers closed under taking
divisors. Require every period of $B$ to lie in $\mathcal J$, and
write $I$ for the set of periods of $A$. The restriction on $B$
is a promise. The algorithms need no membership test for
$\mathcal J$, and no uniformity in a description of this set
is assumed.
If $I\not\subseteq\mathcal J$ no nonempty quotient is possible,
since every period of $A$ divides some product period.
Call a squarefree $R$ admissible if
\begin{equation}\label{cap:test}
 \gcd(a,R)>1 \quad\text{and}\quad
 \operatorname{lcm}(a,R)\in\mathcal J
                       \qquad\text{for every } a\in I.
\end{equation}

\subsection{The cost of the first ambiguity}\label{sec:mass}

For an admissible $R$ set $w(R)=2^{\omega(R)-1}R$.
Condition~\eqref{cap:test} forces $R>1$ since $I$ is nonempty.
We first count periodic states. This yields both the obstruction
to ambiguity and the minimum total size of an ambiguous target.

The construction in the proof of Naquin and Gadouleau
\cite[Lemma~33]{NG}, applied to the primes dividing $R$, already
gives the pair below after removal of common cycles. Indeed,
the least common multiple of a subset of these primes is their
product $t$, and the difference of the two multiplicities at $t$
is $\pm R/t$ with alternating signs. What remains is to minimize
the cost under the period restriction, to prove the lower bound
for arbitrary quotients, and to characterize equality.

\begin{theorem}\label{cap:mass}
Suppose $I\subseteq\mathcal J$. If there is no admissible $R$, no
allowed target has two distinct quotients. Otherwise let
$m$ be the minimum of $w(R)$ over admissible $R$.
There is a unique minimizer $R_*$. Write
\begin{equation}\label{cap:trade}
 Z_+-Z_-=\prod_{p\mid R_*}(C_p-pC_1),
\end{equation}
taking the positive and negative parts with disjoint supports.
For every $B$ with periods in $\mathcal J$ and $c_A(B)\ge2$,
\[
 |\operatorname{Per}(B)|\ge r m,\qquad |B|\ge D m .
\]
Equality in the first bound holds precisely for
$B\cong A\times Z_+\times W$, where $W$ has just one periodic
state. Its only quotients are $Z_+\times W$ and $Z_-\times W$.
Equality in the second bound requires $W=C_1$ and hence determines
a unique target up to isomorphism.
\end{theorem}

\begin{proof}
We first exhibit a pair and then prove that every difference
between two quotients costs at least as many periodic states.

\paragraph{Construction.}
For any admissible $R$, expand the product in \eqref{cap:trade}
with $R$ in place of $R_*$. As in Lemma~\ref{bi:two}, each
subset of primes gives a distinct length $t\mid R$ with coefficient
$\pm R/t$. Each term therefore
accounts for $R$ states, and half the terms have each sign.
Both parts have size $w(R)$. Multiplication by $C_a$ kills a factor
for every $a\in I$, so Lemma~\ref{bi:project} makes the two
products by $A$ isomorphic. All resulting periods divide an allowed
$\operatorname{lcm}(a,R)$.

The cost $w$ is injective on squarefree integers greater than one.
Indeed, the odd part of $w(R)$ recovers all odd primes of $R$,
and adjoining the prime
two multiplies the cost by four. Thus whenever a choice is possible
the minimizer is unique.

\paragraph{A lower bound from a single difference.}
Take nonisomorphic quotients $X,Y$ of an allowed target. Choose
a shortest repeating word of attached rooted trees, up to rotation,
for which the two lists of cycle multiplicities differ.
Let $z_t$ denote the difference at length $t$ for this word, taking
zero at missing lengths. Multiplication by $C_a$ preserves the
word by Section~\ref{sp:words}. By Lemma~\ref{bi:project}, for
every $a\in I$ and $s\ge1$ we have
\begin{equation}\label{cap:massrow}
    \sum_{t:\,\operatorname{lcm}(a,t)=s} t z_t=0 .
\end{equation}
Indeed, multiply the projected multiplicity equation by $s/a$,
using $s\gcd(a,t)=at$.

For $d\ge1$ put $F(d)=\sum_{d\mid t}t z_t$.
Summing \eqref{cap:massrow} over $s$ gives $F(1)=0$.
Some $F(d)$ is nonzero, as seen at the largest $t$ with $z_t\ne0$.
Choose any $d$ minimal under divisibility with $F(d)\ne0$.
If $\gcd(a,d)=1$, then $d\mid t$ exactly when
$d\mid\operatorname{lcm}(a,t)$, so summing \eqref{cap:massrow}
over $d\mid s$ would give $F(d)=0$. Thus $d$ meets every $a$.
Some component on one side has period divisible by $d$.
Pairing it with every period of $A$ and using downward closure
shows that $R=\prod_{p\mid d}p$ is admissible.

\paragraph{A signed count for every subset of prime powers.}
We use the prime-power tests and alternating sums of
\cite[Secs.~3.2--3.3]{rank} on the signed masses $t z_t$.
Write $d=q_1\cdots q_k$ for its distinct maximal prime powers.
Since $F(1)=0$, we have $d>1$ and $k\ge1$.
Group the lengths $t$ by the exact set
$S=\{i:q_i\mid t\}$. By inclusion--exclusion, the signed number
of periodic states in group $S$ is
\[
  \sum_{t:\,\{i:q_i\mid t\}=S} t z_t
   =\sum_{S\subseteq T\subseteq [k]}(-1)^{|T|-|S|}
          F\Bigl(\prod_{i\in T}q_i\Bigr)
   =(-1)^{k-|S|}F(d),
\]
where $[k]=\{1,\ldots,k\}$. The last step uses minimality of $d$.
Thus half of the $2^k$ groups force at least $|F(d)|$ periodic
states in $X$, and half force the same in $Y$. As $F(d)$ is a
nonzero multiple of $d$, each quotient has at least
\[
  2^{k-1}|F(d)|\ \ge\ 2^{k-1}d\ \ge\ w(R)\ \ge\ m
\]
periodic states. Both the number of periodic states and the total
number of states multiply under direct products. This gives both
bounds.

\paragraph{The equality case.}
Suppose $|\operatorname{Per}(X)|=|\operatorname{Per}(Y)|=m$.
Every inequality must be sharp for \emph{every} divisibility-minimal
choice of $d$. Thus each such $d$ is squarefree and equals $R_*$.
All periodic states on both sides belong to the chosen word.
Each group has occurrences on just the side prescribed by its sign.

Exchange the two quotients if necessary so that $F(R_*)=R_*$.
The group divisible by $R_*$ consists of a single $R_*$-cycle in $X$
and nothing in $Y$. Hence $F$ vanishes on proper multiples of $R_*$.
Every index with nonzero $F$ is divisible by a minimal such index,
so $F$ vanishes everywhere else too. Inverting the finite sums over
multiples gives
\[
 t z_t =
 \begin{cases}
 R_*\,\mu(R_*/t),& t\mid R_*,\\
 0,& t\nmid R_*,
 \end{cases}
\]
where $\mu$ is the M\"obius function. No common occurrences can
be added on the two sides, since the groups already use all the
available periodic states. The length-one term forces
the chosen word to have length one. Thus every cycle vertex carries
the same rooted tree. Adding a loop at its root gives $W$, and the
two quotients are exactly the stated pair.

Suppose there were a third quotient class represented by $V$.
As $|\operatorname{Per}(B)|=rm$, the map $V$ also has exactly
$m$ periodic states. Applying the equality argument to $X,V$
gives $Z_+\times W'$ and $Z_-\times W'$ in some order. The
tree attached at any cycle vertex of $X$ determines $W'$ up to
isomorphism, so $W'\cong W$. The periodic part of $X$ fixes
which sign it has, since $Z_+$ and $Z_-$ are distinct. Hence
$V\cong Y$, a contradiction.

Conversely, any such $W$ preserves the two distinct periodic parts
of the quotients and gives equality in the periodic bound. Equality
in total size forces all quotient states to be periodic, so $W=C_1$.
\end{proof}

\paragraph{Power-of-two sizes.}
If the target size is required to have the form $D2^b$, the least
ambiguous size is $D n$ with $n=2^{\lceil\log_2 m\rceil}$.
The lower bound follows from the theorem. Adding $n-m$ common
fixed points to both quotients achieves ambiguity, since $I$ is
allowed. This alone need not preserve the exact count.

One can attain exactly two classes at this rounded size as well.
If $n=m$ this is the theorem. If $n-m\ge2$, let $W_0$ be a path
ending in a loop, with $n-m$ states in all, and take
$X_0=Z_++W_0$. For every quotient $V$ of $A\times X_0$,
Lemma~\ref{bi:project} gives $C_a\times V\cong C_a\times X_0$
for all $a\in I$. These projections preserve each shortest cyclic
word of attached trees (Section~\ref{sp:words}). There are two
words here, one with a singleton tree and one with the nontrivial
tree of $W_0$. The projection equalities therefore split by word.
Applying Lemma~\ref{bi:project} in the reverse direction to each
part, the permutation part has exactly two choices by
Theorem~\ref{cap:mass}, and the other part has only one by
Lemma~\ref{ha:unique}. Both combinations work by distributivity.

If $n-m=1$, then $m$ is odd and $R_*$ is a single odd prime
$p=m$ dividing every $a$. Take the product with $(p+1)C_1$.
All quotient periods divide $\gcd I$ by projection. Each prime
dividing $\gcd I$ is itself admissible and hence at least $p$.
The only possible lengths up to $p+1$ are one and $p$, giving
exactly $(p+1)C_1$ and $C_p+C_1$. This proves the assertion,
including the full-cube case when $D$ is a power of two.

\subsection{From two choices to every realizable function}

\begin{theorem}\label{cap:all}
Fix $A$ and $\mathcal J$ with $I\subseteq\mathcal J$.
The decision, uniqueness and parity bounds of Theorem~\ref{main}
all persist under this period restriction, even for local successors.
Moreover the following alternatives are exhaustive.
\begin{enumerate}
\item If no admissible $R$ exists, every permitted target has at
most one quotient class.
\item If some admissible $R$ exists, every function in
\eqref{wh:prod} occurs exactly, with the promises of
Theorem~\ref{loc:whole}. In particular every fixed positive bit
is PSPACE-complete on these targets, even on a supplied product.
\end{enumerate}
\end{theorem}

\begin{proof}
The zero-or-one reductions in Section~\ref{sec:locality} have
exactly the periods in $I$. The absence of ambiguity when no
admissible $R$ exists follows from Theorem~\ref{cap:mass}.

Conversely, an admissible $R$ rules out a fixed point in $A$.
Remove primes from $R$ until the remaining set is inclusion-minimal
among those meeting every $a$. Admissibility is preserved.
If $\gcd I=1$, use just this choice of primes in the construction
of $Z_+$ in Theorem~\ref{loc:whole}. All template periods divide $R$.
Thus every product period divides some allowed
$\operatorname{lcm}(a,R)$. If $\gcd I>1$, the template cycle has
length $\gcd I$ and the product periods already belong to $I$.
The padding and the optional zero test also use only $I$.
No other part of the proof changes.
\end{proof}

For the bound that each period is at most $M$, define
\[
  M_*(A)=\min_{S}\ \max_{a\in I}
        \operatorname{lcm}\!\left(a,\prod_{p\in S}p\right),
\]
where $S$ runs through inclusion-minimal sets of primes meeting
every period, and the empty minimum is infinity. Thus if $M<\max I$
there is no solution. From $\max I$ up to but excluding $M_*(A)$,
the count is always zero or one. From $M_*(A)$ onwards the full
numerical characterization holds whenever $M_*(A)$ is finite.

\begin{proof}[Proof of Theorem~\ref{main:threshold}]
Apply Theorems~\ref{cap:all} and~\ref{cap:mass} to
$\mathcal J=\{1,\ldots,M\}$.
\end{proof}

\subsection{Two examples and the role of the period restriction}

\paragraph{Six is the first allowed length that can create a choice.}
For $A=C_2+C_3$ we have $M_*(A)=6$. Existence is already
PSPACE-complete at $M=3$. Up to $M=5$, a supplied quotient
certifies uniqueness. At $M=6$, deciding whether a supplied quotient
is unique is itself PSPACE-complete. Indeed the positive functions
taking values one and two according to a polynomial-space predicate
are available by Theorem~\ref{cap:all}.

At the first ambiguity the minimizing $R_*$ is six. Expanding
$(C_2-2C_1)(C_3-3C_1)$ gives
\[
   Z_+=C_6+6C_1,\qquad Z_-=3C_2+2C_3,\qquad
   B_*=6C_2+6C_3+5C_6.
\]
Theorem~\ref{cap:mass} rules out a smaller example even if the
target may have transient states. In fact for each integer $s\ge1$
the full fibre of $sB_*$ consists of
\[
             (s-j)Z_++j Z_-,\qquad 0\le j\le s.
\]
To see this directly, every quotient must be a permutation with lengths
dividing six. If $x_i$ counts its $i$-cycles, the rows for lengths
two and three give
$x_1+2x_2=x_1+3x_3=6s$. Hence $x_2=3j$, $x_3=2j$ and
$x_1=6(s-j)$ for an integer $j$. The size $12s$ forces $x_6=s-j$.
Conversely all these choices work by distributivity.

\paragraph{A larger period bound can reduce the state cost.}
A common prime divisor of all periods makes $M_*(A)=\max I$.
It need not minimize the number of states when longer periods are
allowed. Take $A=C_{26}+C_{39}$. At $M=39$ the common prime
$13$ gives $m_M=13$. The only other inclusion-minimal choice of
primes is $\{2,3\}$. It needs period $78$, but at that bound it
gives $m_M=12$. The smallest ambiguous target shrinks from
$65\cdot13=845$ to $65\cdot12=780$ states.

\paragraph{Why downward closure matters.}
For $I=\mathcal J=\{2,3,5,30\}$ the value $R=30$ passes
\eqref{cap:test}. Yet a quotient component can have only length
one or $30$. Indeed its length must divide $30$, and any nontrivial
proper divisor yields a product period $6,10$ or $15$ against one
of the three prime periods. The two possible lengths are separated
by projection with $C_2$, even with arbitrary attached trees.
So every permitted target here has at most one quotient.

\section{Completing the classification}\label{sec:conclusion}

\begin{proof}[Proof of Theorem~\ref{main}]
For $r\ge2$ combine Theorems~\ref{sp:upper} and~\ref{ha:hard}.
For $r=1$ the height-zero case is immediate and
Proposition~\ref{lo:one} settles height one. For $h\ge2$ take
$d=h-1$ and combine Propositions~\ref{lo:upper}, \ref{do:dom}
and~\ref{do:embed}. Lemma~\ref{pre:oracle} identifies the
height-two case and places every fixed depth in the counting
hierarchy by induction. Proposition~\ref{lo:local} ensures uniqueness.
For a divisor with a fixed point, Lemma~\ref{bi:project} reduces the
binary-index problem to checking index zero and existence. Otherwise
$r\ge2$, and the claimed bit results follow from
Theorems~\ref{bi:shift} and~\ref{sp:upper}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{uniform}]
With $|P|\ge2$ or unbounded height, Theorem~\ref{sp:upper} applies
since the period lcm is fixed. With $|P|=1$ and fixed height bound,
Propositions~\ref{lo:one} and~\ref{lo:upper} give the respective
upper bounds. In the first of these the degree $D$ is given in
binary and the tests on the target do not require listing $A$.
The same tests hold automatically for $D=1$.
Height zero with $|P|=1$ is immediate. Fixed points imply
cancellation by Lemma~\ref{bi:project}.

For each required exact height choose one fixed divisor with periodic
part $P$, attaching a path of that height to a periodic state. On a
cube fill to the next power of two with leaves on a periodic state
when the height is positive. At height zero the cube family is nonempty
only when $|P|$ itself is a power of two. Use Theorem~\ref{main}
for these fixed divisors. This also handles the unbounded case for
$|P|\ge2$, by choosing height one. For $|P|=1$ and unbounded height
use Theorem~\ref{ha:path}. All selected divisors have efficient jumps.
\end{proof}

\subsection*{What the classification leaves open}

Two or more periodic states force PSPACE-completeness for the
first three tests. With one periodic state their complexity
depends on height. The presence of a fixed point determines
cancellation. A bound on periods separates these issues further.
Even when a second quotient is impossible, deciding whether
the first exists may be PSPACE-complete.
Theorems~\ref{cap:mass} and~\ref{cap:all} locate the first ambiguity
both in size and in allowed periods.

The most concrete remaining oracle question occurs at height three.
The problem $E_2$ is equivalent under polynomial-time many-one
reductions to equality of two multisets of witness counts, closely
related to Ben Daniel's Problem~2 \cite{BD}. To see the encoding detail,
pad the possible child indices of both roots to a common bit width.
Give an absent child count zero and a present child count one plus its
degree. The extra witness distinguishes a leaf from a missing child.
Conversely, make every row index a child, including rows of count
zero, and attach one leaf per accepting witness. A difference of
two witness counts on $b$ bits can also be handled by adding the
same $2^b$ to every value and complementing the second predicate.

Put $\mathcal C_0=\mathsf P$ and
$\mathcal C_{i+1}=\mathsf{PP}^{\mathcal C_i}$. If
$\mathsf{PP}^{E_2}=\mathcal C_3$, the height-three row would become
$\mathsf{coNP}^{\mathcal C_3}$-complete. More generally the identity
$\mathsf{PP}^{E_d}=\mathcal C_{d+1}$ would give
$\mathsf{coNP}^{\mathcal C_{d+1}}$ at height $d+1$.
The outer universal test remains in each case.
None of these identities for $d\ge2$ is assumed or proved here.

\subsection*{Finite checks}

We checked the state bound separately from the circuit constructions.
For all 77 map types on at most five states and all 550 quotient
types on at most seven states we formed the actual products.
We pruned leaves, sorted the rooted tree types and compared the
resulting directed cycles up to rotation. Of the 42,350 pairs,
grouping by divisor and target gave 1,340 groups with more than
one quotient. Taking the divisor closure of the target periods as
$\mathcal J$, we found 71 groups attaining the periodic lower bound.
Each had exactly two classes with a single common attached tree
type. Of these, 21 also attained the lower bound on total size.

For permutation divisors with one cycle at each length of any
nonempty subset of $\{1,\ldots,8\}$, we separately enumerated
the partitions of quotient sizes through twenty. The restrictions
were integer caps through 64 and the other divisor-closed subsets
of $\{1,\ldots,10\}$ containing the divisor periods. This gave
691,815 divisor--quotient pairs and 19,218 divisor--restriction
pairs. For 2,991 of the latter pairs the predicted minimum quotient
size was at most twenty. In each such case the smallest ambiguous
target was unique and had the two
predicted quotients. For $C_2+C_3$ we also enumerated all partitions
of $12s$ for $1\le s\le4$ and obtained $s+1$ classes for $sB_*$.
These finite checks do not test asymptotic resource bounds.

\paragraph{Reproducibility.}
The \href{https://github.com/nuuttikuosa/mathematics-research-artifacts/tree/fixed-divisor-v1.0.0/fixed-divisor-reproducibility}{versioned reproduction package}
contains the finite-check script, its expected output, and SHA-256
hashes for this submission archive and its \texttt{main.tex}.

\end{document}